\documentclass[11pt,a4paper]{article}

\usepackage[margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype,flafter,placeins}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing,patterns,shapes.geometric}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[hidelinks]{hyperref}
\usepackage{orcidlink}

\hypersetup{pdftitle={Most probable convex hulls under a common displacement law},pdfauthor={Pedro M. M. de Castro}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ip}[2]{\langle #1, #2 \rangle}
\newcommand{\norm}[1]{\lVert #1 \rVert}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\Op}{O_{\mathrm{poly}}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\Part}{{\normalfont\textsc{Partition}}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\proj}{proj}

\definecolor{navy}{HTML}{163A5C}
\definecolor{pine}{HTML}{0E5447}
\definecolor{ember}{HTML}{9E3E0E}
\definecolor{navytxt}{HTML}{0D263E}
\definecolor{pinetxt}{HTML}{08382F}
\definecolor{embertxt}{HTML}{6B2404}
\definecolor{tint}{HTML}{EAF2F8}
\definecolor{mint}{HTML}{E7F4F0}
\definecolor{warm}{HTML}{FCECE0}

\allowdisplaybreaks[2]
\title{Most probable convex hulls under a common displacement law}
\author{Pedro M. M. de Castro\,\orcidlink{0000-0002-9470-7458}\\
\small Centro de Inform\'atica, Universidade Federal de Pernambuco\\
\small Recife, Pernambuco, Brazil\\
\small \texttt{pmmc@cin.ufpe.br}}
\date{December 26, 2026}

\begin{document}
\maketitle

\begin{abstract}
Suppose that $n\ge3$ independent planar Gaussian points have rational centres and identity covariance. Which set of labels is most likely to form the vertices of their convex hull? We prove that finding such a set is NP-hard even for centres in general position and arbitrary tie breaking. The same holds for boundary cycles up to rotation and reversal. We arrange pairs of competing points along a convex chain, where neighbouring pairs share a random anchor. Its position affects which point wins on each side. In the second-order expansion for a complete list of winners, each pair interaction has a factor that decays with distance. We give each integer of a \Part{} instance a group of alternating choices and tune how strongly the groups interact to offset this decay. The most probable hull then reveals a partition of minimum discrepancy. The additive and relative threshold problems are NP-hard even with promise gaps that may be exponentially small. The reductions extend to planar beta laws (fixed rational $a\ge0$), beta-prime laws (fixed rational $\alpha>0$, including Cauchy), and fixed invertible linear images with polynomial-time computable matrix entries. Even on four sites, every most probable Delaunay triangulation can have a triangular boundary while every most probable hull has four vertices. We formalized all ten numbered results in Lean~4.
\end{abstract}

\medskip
\noindent\textbf{AI-use disclosure.}
The author formulated the research questions and directed the work, using OpenAI's ChatGPT and Codex for literature retrieval, symbolic and numerical checks, Lean formalization, illustrations, drafting, and an independent audit. Codex proposed the reduction from \Part{} and helped develop the spectral method for choosing the weights in Lemma~\ref{lem:weights}. The author also used Google's Antigravity to organize and revise the exposition and to conduct the literature search, and Anthropic's Claude to carry out an additional independent audit and to revise the exposition, citations, and figures. Responsibility for the mathematical statements and the final manuscript rests entirely with the author.

\medskip
\noindent\textbf{Keywords.}
Convex hull, uncertain points, Gaussian displacement, NP-hardness.

\section{Introduction}\label{sec:intro}

Suppose we measure the positions of seven noisy sites repeatedly. In Fig.~\ref{fig:opening}(b) and Fig.~\ref{fig:opening}(c), the same six labels occur on the convex hull, but the neighbours of $B$ change from $A,C$ to $C,D$. In Fig.~\ref{fig:opening}(d), $B$ lies inside the pentagon $ACDEF$. Which set of labels is most likely to form the hull vertices? Does the answer change if we also record their cyclic order?

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{gaussian-hulls.pdf}
\caption{Seven independent planar Gaussian sites have the same spread in every direction and at every site (schematic scale). In~(a), each bell shows one site's density, and the inset fixes the realized positions of the blue sites $A,C,D,E,F,G$ while testing three positions for~$B$ (diamonds). Dashes show the pentagon $ACDEF$. Read cycles clockwise from~$A$. In~(b), $B$ replaces $AC$ by $AB$ and $BC$ (cycle $ABCDEF$). In~(c), $B$ replaces $CD$ by $CB$ and $BD$ (cycle $ACBDEF$, same vertex set, different cycle). In~(d), $B$ joins~$G$ inside $ACDEF$. Each boundary persists under small moves of all seven sites.}
\label{fig:opening}
\end{figure}

For $n$ fixed sites present independently with known probabilities, Suri, Verbeek, and Y{\i}ld{\i}z~\cite{suri} find a most likely hull in $O(n^3)$ arithmetic operations. In this model Fern\'andez Goycoolea et al.~\cite{rectilinear} find a most likely \emph{rectilinear} hull of planar points in general position in $O(n^2\log n)$ time and prove NP-hardness for fixed $d\ge3$. For ordinary planar hulls, allowing finitely many locations per site and possible absence gives NP-hardness~\cite{suri}.

Here every site is present and each specific polygon has probability zero. We record the \emph{cycle} of hull labels up to rotation and reversal, or their \emph{set}, summing over its cycles. Under each convention, a \emph{mode} is any answer of maximum probability $p_*$.

Each of $n\ge3$ sites has a rational centre $\mu_i\in\Q^2$ and position $X_i=\mu_i+Z_i$. The displacements $Z_i$ are independent draws from one absolutely continuous planar law. The coordinates of $Z_i$ may be dependent and its mean need not exist. Given the other sites, $X_i$ hits any fixed point, line or circle with probability zero. Thus a realization $(X_1,\ldots,X_n)$ almost surely has distinct points, no three collinear and no four cocircular.

We fix the law, write rationals in binary and count bit operations. A real is \emph{polynomial-time computable} if, given $k$ in unary, we can compute a rational within $2^{-k}$ of it in polynomial time. Centres in \emph{general position} have distinct abscissas, no three collinear and no four cocircular. Our search reduction decides any language in NP in polynomial time with one oracle call. The oracle may return any repetition-free list representing any mode.

\begin{theorem}\label{thm:main}
For either convention (sets or cycles), finding a mode from $n \ge 3$ rational centres in general position is NP-hard for the standard planar Gaussian law and for each density
\[
 \frac{a + 1}{\pi}(1 - \norm{z}^2)^a \quad (\norm{z} < 1), \qquad
 \frac{\alpha}{2\pi}(1 + \norm{z}^2)^{-1 - \alpha/2} \quad (z \in \R^2),
\]
where $a \ge 0$ and $\alpha > 0$ are fixed rationals and the first density vanishes outside the open unit disk. The result extends to every fixed invertible linear image of these laws whose matrix entries are computable in polynomial time in the requested precision. Each reduction makes one oracle query and succeeds under arbitrary tie breaking.
\end{theorem}

Here $\norm{\cdot}$ is the Euclidean norm. The beta and beta-prime laws (parameters $a$ and $1+\alpha/2$~\cite{kabluchko}) include the uniform disk ($a=0$) and isotropic Cauchy law ($\alpha=1$). The last clause covers any fixed positive definite Gaussian covariance $\Sigma=LL^\top$ with polynomial-time computable entries. Computing its Cholesky factor $L$ uses arithmetic and square roots with fixed positive pivots~\cite[Theorem~4.2.7]{golub}.

Why does the common law matter? In the earlier Gaussian reduction~\cite[Theorem~8]{delaunay}, one can scale a site's standard deviation and signed distance to a fixed supporting line together. This preserves the crossing probability while changing the size of the added triangle and hence the chance of covering other points. Here we control only the centres. Theorem~\ref{thm:main} answers the common-variance question~\cite[p.~57]{delaunay} already for covariance $I_2$.

\begin{theorem}\label{thm:decision}
For either convention and any law in Theorem~\ref{thm:main}, consider inputs consisting of $n \ge 3$ rational centres in general position together with two rationals $0 < \zeta, \eta < 1$. Both promise problems below are NP-hard:
\[
\begin{array}{lcc}
 & \text{Yes} & \text{No} \\
 \text{Additive gap} & p_* > \zeta + \eta & p_* < \zeta - \eta \\
 \text{Relative gap} & p_* \ge \zeta & p_* \le (1 - \eta)\zeta
\end{array}
\]
One polynomial-time many-one reduction serves both problems and both conventions simultaneously, producing instances with dyadic gap $\eta = 2^{-k_0}$ and integer $1 \le k_0 \le 1500n$.
\end{theorem}

Outside a row's promise any answer is allowed. Since $\eta$ can be exponentially small, Theorem~\ref{thm:decision} does not imply constant-factor hardness. Section~\ref{sec:calibration} constructs both rationals and bounds $k_0$.

Both results follow from Theorem~\ref{thm:criterion}. Section~\ref{sec:chain} gives the geometry, Sections~\ref{sec:reduction}--\ref{sec:weights} prove the criterion, and Sections~\ref{sec:applications}--\ref{sec:computation} apply it to our laws and their linear images.

Related objectives include point-in-hull probabilities~\cite{agarwal}, individual vertex probabilities~\cite{yan}, expected coverage~\cite{atalay}, expected edge counts for centres in the unit disk under isotropic Gaussian noise~\cite{huiberts}, and probabilities of unlabelled combinatorial types for $d+2$ i.i.d.\ points in~$\R^d$~\cite{kabluchko}. We maximize the probability of one labelled answer.

\subsection{What is lost on taking the boundary?}\label{sec:prelim}

A labelled Delaunay triangulation records the label triples with empty open circumdisks~\cite{delaunay}. Edges incident to exactly one triple form the boundary cycle. Finding a modal triangulation is NP-hard for standard Gaussian displacements~\cite[Theorem~4]{delaunay}. Does taking its boundary give a modal hull? Several triangulations can share a cycle and several cycles can share a set, so their probabilities add.

\begin{proposition}\label{prop:separation}
For every absolutely continuous planar displacement law, there exist four rational centres in general position for which every modal labelled Delaunay triangulation has a triangular boundary while every modal labelled convex hull (under both set and cycle conventions) has four vertices.
\end{proposition}

\begin{proof}
\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.0,line cap=round,line join=round,>=Latex,every node/.style={text=black}]
\tikzset{
  hull/.style={navy,thick},
  diag/.style={pine,thick,dashed},
  arc/.style={ember,thick,densely dotted},
  site/.style={circle,fill=navy,inner sep=1.6pt},
  probe/.style={diamond,fill=ember,draw=black,thin,inner sep=1.5pt},
  prob/.style={font=\footnotesize\bfseries,text=black}
}
\pgfmathsetmacro{\ax}{1.15}
\pgfmathsetmacro{\cy}{1.72}
\pgfmathsetmacro{\yc}{(\cy*\cy - \ax*\ax)/(2*\cy)}
\pgfmathsetmacro{\circR}{\cy - \yc}
\pgfmathsetmacro{\angA}{180 + atan2(\yc,\ax)}
\pgfmathsetmacro{\angB}{360 - atan2(\yc,\ax)}

\begin{scope}[shift={(0,0)}]
  \coordinate (A) at (-\ax,0);
  \coordinate (B) at (\ax,0);
  \coordinate (C) at (0,\cy);
  \coordinate (D) at (0,-1.12);
  \fill[tint] (A)--(C)--(B)--(D)--cycle;
  \draw[arc] (A) arc[start angle=\angA,end angle=\angB,radius=\circR];
  \draw[hull] (A)--(C)--(B)--(D)--cycle;
  \draw[diag] (A)--(B);
  \node[site,label={[black]left:$A$}] at (A) {};
  \node[site,label={[black]right:$B$}] at (B) {};
  \node[site,label={[black]above:$C$}] at (C) {};
  \node[probe,label={[black,yshift=1.5pt]left:$D$}] at (D) {};
  \node[font=\small] at (0,-1.50) {(a) Diagonal $AB$};
  \node[font=\footnotesize] at (0,-1.87) {$U<q_-$};
  \node[prob] at (0,-2.22) {Triangulation $0.3$};
\end{scope}
\begin{scope}[shift={(4.15,0)}]
  \coordinate (A) at (-\ax,0);
  \coordinate (B) at (\ax,0);
  \coordinate (C) at (0,\cy);
  \coordinate (D) at (0,-0.34);
  \fill[tint] (A)--(C)--(B)--(D)--cycle;
  \draw[arc] (A) arc[start angle=\angA,end angle=\angB,radius=\circR];
  \draw[hull] (A)--(C)--(B)--(D)--cycle;
  \draw[diag] (C)--(D);
  \node[site,label={[black]left:$A$}] at (A) {};
  \node[site,label={[black]right:$B$}] at (B) {};
  \node[site,label={[black]above:$C$}] at (C) {};
  \node[probe] at (D) {};
  \node[font=\footnotesize,text=black] at (0.32,-0.04) {$D$};
  \node[font=\small] at (0,-1.50) {(b) Diagonal $CD$};
  \node[font=\footnotesize] at (0,-1.87) {$q_-<U<q_+$};
  \node[prob] at (0,-2.22) {Triangulation $0.3$};
\end{scope}
\begin{scope}[shift={(8.30,0)}]
  \coordinate (A) at (-\ax,0);
  \coordinate (B) at (\ax,0);
  \coordinate (C) at (0,\cy);
  \coordinate (D) at (0,0.60);
  \fill[tint] (A)--(C)--(B)--cycle;
  \draw[arc] (A) arc[start angle=\angA,end angle=\angB,radius=\circR];
  \draw[hull] (A)--(C)--(B)--cycle;
  \draw[diag] (A)--(D) (B)--(D) (C)--(D);
  \node[site,label={[black]left:$A$}] at (A) {};
  \node[site,label={[black]right:$B$}] at (B) {};
  \node[site,label={[black]above:$C$}] at (C) {};
  \node[probe] at (D) {};
  \node[font=\footnotesize,text=black] at (0,0.24) {$D$};
  \node[font=\small] at (0,-1.50) {(c) Triangular hull};
  \node[font=\footnotesize] at (0,-1.87) {$U>q_+$};
  \node[prob] at (0,-2.22) {Modal triangulation $\mathbf{0.4}$};
\end{scope}
\draw[decorate,decoration={brace,mirror,amplitude=5pt},black,semithick] (-1.35,-2.48)--(5.50,-2.48)
  node[midway,below=6pt,font=\small,text=black] {\textbf{Most likely hull} $ADBC$\quad $0.3+0.3=\mathbf{0.6}$};
\draw[decorate,decoration={brace,mirror,amplitude=5pt},black,semithick] (6.95,-2.48)--(9.65,-2.48)
  node[midway,below=6pt,font=\small,text=black] {Hull $ABC$\quad $0.4$};
\end{tikzpicture}
\caption{Different boundaries for the modal triangulation and hull (Proposition~\ref{prop:separation}, limiting masses). In the drawing, $A,B,C$ and their circumcircle (dotted arc) stay fixed as $D$ (diamond) rises. In the experiment all four sites move independently. The $30$th and $60$th percentiles $q_-,q_+$ refer to the marginal law of $U=Y_D-(Y_A+Y_B)/2$, the vertical displacement of $D$ relative to the midpoint of $AB$. In~(a), the Delaunay diagonal is $AB$. In~(b), $D$ enters the circle and the diagonal becomes $CD$. Each of these two triangulations has mass $0.3$. In~(c), $D$ crosses $AB$ and joins $A,B,C$, giving the modal triangulation with mass $0.4$. The hull combines (a) and (b), giving $ADBC$ mass $0.6$.}
\label{fig:four}
\end{figure}
Place $A, B, C$ at the vertices of a tall triangle so that, as $D$ rises, $D$ crosses the circumcircle of $ABC$ before crossing base $AB$ (Fig.~\ref{fig:four}). Write $Y_i$ for the vertical displacement of site~$i$ and set $U = Y_D - (Y_A + Y_B)/2$. Conditioning on $Y_A, Y_B$ shows that $U$ takes each value with probability zero, so there exist real numbers $q_- < q_+$ with $\Prob(U < q_-) = 0.3$ and $\Prob(U < q_+) = 0.6$. Put $\delta = q_+ - q_- > 0$ and, for large $R > 0$, assign $A, B, C, D$ the centres
\[
 (-R, 0), \qquad (R, 0), \qquad (1, R^2/\delta), \qquad (0, -q_+).
\]
Fix the displacements and let $R \to \infty$. Segment $X_AX_B$ has slope $O(1/R)$ and its midpoint differs in abscissa from $X_D$ by $O(1)$, so $X_D$ lies at signed height $U - q_+ + o(1)$ above it.

Write $[P_1 P_2 P_3] = \det(P_2 - P_1, P_3 - P_1)$ for twice the signed triangle area. In the $4\times 4$ incircle determinant with rows $(x_I, y_I, x_I^2 + y_I^2, 1)$~\cite{shewchuk}, subtract row~$D$ from rows $A, B, C$. This leaves differences of squares in column~$3$. Next subtract $2x_D$ times column~$1$ and $2y_D$ times column~$2$ from column~$3$, which becomes $\norm{X_I - X_D}^2$ in rows $A, B, C$. Expanding along column~$4$ and then along column~$3$ gives $\norm{X_A - X_D}^2 [BCD] + \norm{X_B - X_D}^2 [CAD] + \norm{X_C - X_D}^2 [ABD]$. As $R \to \infty$, we have $\norm{X_A - X_D}^2, \norm{X_B - X_D}^2 \sim R^2$, $\norm{X_C - X_D}^2 \sim R^4/\delta^2$, $[BCD], [CAD] \sim R^3/\delta$, and $[ABD] = 2R(U - q_+) + O(1)$. Dividing the three terms by $R^5$ yields limits $1/\delta$, $1/\delta$, and $2(U - q_+)/\delta^2$, whose sum is $2(U - q_-)/\delta^2$. Since $[ABC] \sim 2R^3/\delta > 0$, a positive determinant places $D$ inside the circumcircle of $ABC$.

For almost every draw and all sufficiently large $R$, $U<q_-$ gives diagonal $AB$, $q_-<U<q_+$ gives diagonal $CD$, and $U>q_+$ puts $D$ inside $ABC$, joined to all three vertices. Dominated convergence for the indicators~\cite{durrett} gives limiting probabilities $0.3$, $0.3$ and $0.4$. The remaining triangulations have limiting total mass zero. Both diagonals give cycle $ADBC$, of limiting mass $0.6$.

Only the comparisons $0.3<0.4<0.6$ matter. They persist at some finite $R$. For fixed displacements almost surely all determinants remain nonzero locally as the centres vary. Dominated convergence gives continuity of the probabilities, allowing nearby rational centres in general position.
\end{proof}

\paragraph{A symmetric example.}
Place all four centres at the origin and let $q_4$ be the probability of convex position. By exchangeability (as in~\cite[p.~4]{delaunay}), each of the six quadrilateral triangulations has mass $q_4/6$ and each of the four triangular triangulations has mass $(1 - q_4)/4$. Each four-cycle allows two diagonals and thus has mass $q_4/3$, while the full four-label set has mass~$q_4$. Simultaneous separation for sets and cycles therefore holds precisely when $q_4/6 < (1 - q_4)/4 < q_4/3$, equivalently $3/7 < q_4 < 3/5$. For sets alone, $q_4/6 < (1 - q_4)/4 < q_4$ gives $1/5 < q_4 < 3/5$. The isotropic planar Cauchy law has $q_4 = 3 - 24/\pi^2 \approx 0.5683$, in both intervals (Appendix~\ref{app:cauchy}). Strict separation persists at arbitrarily close rational centres in general position.

\paragraph{Additive sampling for Gaussian inputs.}
We use the Gaussian model of~\cite[Lemma~22 and Theorem~23]{delaunay}, with $X_i=\mu_i+A_iZ_i$, independent standard Gaussian $Z_i$, rational centres and invertible rational $A_i$. Appendix~\ref{app:sampling} adapts the Delaunay sampler to both hull conventions, including $n=3$. For rational $0<\varepsilon,\delta<1$, one batch yields a most frequent valid set and a most frequent valid cycle. We divide valid counts by all draws, including rejections. With probability at least $1-\delta$, for both conventions the largest valid frequency estimates $p_*$ within $\varepsilon/2$ and the returned list has probability at least $p_*-\varepsilon$. Time is polynomial in input length and $1/\varepsilon$, with exponentially many draws at $\varepsilon=2^{-1500n}$.

\subsection{How a convex chain encodes a partition}\label{sec:overview}

In \Part{}~\cite[Problem~20]{karp}, given $m\ge2$ positive integers $a_1,\ldots,a_m$ in binary, can we choose signs $\sigma_i\in\{-1,+1\}$ so that $\Delta=\sum_i a_i\sigma_i=0$? One positive integer cannot split equally. For $(3,5,6,8)$, $(+,-,-,+)$ gives $\Delta=0$ and $(-,-,-,+)$ gives $\Delta=-6$. We want the probability of a hull encoding these signs to fall below a common value by about $\Delta^2$ small units, here $0$ and $36$.

The key is the expansion $-\Delta^2=-\sum_i a_i^2-2\sum_{i<j}a_i a_j\sigma_i\sigma_j$. Each pair has coefficient $-2a_i a_j$ regardless of its separation, much as Karp~\cite{karp} uses $a_i a_j$ as cut weights. P\'erez-Lantero~\cite{perez} encodes a sum in the hull area when the base points are present. Here the sum must govern the probability of one hull.

Place sites called \emph{anchors} along a concave parabola. In each \emph{span}, the interval between consecutive anchors, two candidates compete for a place on the hull. A left winner records $+1$ and a right winner $-1$. Neighbouring spans share a random anchor, just as Delaunay tests can share a site~\cite{delaunay}. First freeze the horizontal coordinates. Given all anchor heights, the local tests are now independent across spans. Each win probability is an entry of a matrix indexed by the two bounding heights. Integrating over all anchor heights multiplies these matrices, much like summing over hidden paths in a hidden Markov model~\cite{lyngso}. Reductions for Bayesian networks~\cite{campos} and nonnegative matrix products~\cite{jantsch} can specify tables or matrices. We can choose only rational centres.

Chen and Xia~\cite[Section~3]{chenxia} use alternating groups to compensate for inverse-square decay in a reduction from \Part{}. Here the decay is geometric. Each integer gets a group of spans whose winners alternate in every mode. The first winner gives its sign. We tune the group's weights to give it different strengths on the two sides, each proportional to its integer. At the slowest decay rate, the first group's right strength times the second's left strength offsets the decay across their gap. The weights cancel faster terms up to a negligible tail.

\paragraph{Formalization.}
We verified all ten numbered results in Lean~4.34.1~\cite{lean}, using Mathlib~\cite{mathlib} and modules from~\cite[Section~15]{delaunay}. The hardness proofs start from NP verifiers and proceed via subset sum and binary \Part{}. Lean checks the machine simulations and polynomial time bounds in Appendix~\ref{app:machines}. Our library~\cite{hulllean} also covers Appendices~\ref{app:cauchy} and~\ref{app:sampling}, the coordinates, cycles and local stability in Fig.~\ref{fig:opening}, and the bounds in the symmetric example. Some formal proofs use different grids, bases, constants and estimates.

\section{A convex chain of spans}\label{sec:chain}

One vertex can affect two neighbouring parts of the hull. We first isolate the two contests, then connect them by integrating over the shared height.

Fix an integer $N\ge2$, span width $W>0$, curvature parameter $M>0$ and nominal candidate height $h>0$. Place $N+1$ \emph{anchors} $A_j$ at $\mu(A_j)=(jW,-Mj^2)$ for $0\le j\le N$. In units $t=X/W$, \emph{span $i$} consists of $[i-1,i]$ and its sites ($1\le i\le N$). Its left and right anchors are $A_{i-1},A_i$. Their centres determine the \emph{reference line} (defined for all real $t$)
\[
 \ell_i(t) = -M\bigl((2i - 1)t - (i - 1)i\bigr).
\]
The slope of $\ell_i$ drops by $2M$ at each new span. The \emph{local coordinates} of $(X,Y)$ are $\xi=X/W-(i-1)$ and the \emph{residual height} $\eta=Y-\ell_i(X/W)$. Thus the two anchor centres have local coordinates $(0,0)$ and $(1,0)$.

The \emph{left candidate} $B_i^+$ and \emph{right candidate} $B_i^-$ compete for a place on the upper hull (Fig.~\ref{fig:span}(a)). Each is the other's \emph{rival}. The \emph{blockers} $C_i^+$ on the left and $C_i^-$ on the right can prevent an edge from appearing by landing above it. For $0<u_i<1/3$, $d_i\in\R$, $0<r\le1/2$ and $c\ge0$, their nominal centres in local coordinates are
\[
 B_i^\pm:\ \left(\frac{1 \mp u_i}{2},\, h \pm d_i\right), \qquad
 C_i^+:\ \left(\frac{r}{2},\, rh - c\right), \qquad
 C_i^-:\ \left(1 - \frac{r}{2},\, rh - c\right).
\]
The shift $d_i$ raises one candidate and lowers the other. As $u_i,d_i\to0$ the nominal edge to a candidate passes $c$ above the adjacent blocker. Near these controls, moving an anchor barely affects the rival test but moves the edge tested by the blocker. This connects adjacent spans. A candidate \emph{wins alone} if it is the only local upper hull vertex strictly between the anchors. Write $s_i=+1$ for a lone left win and $s_i=-1$ for a lone right win. For $s\in\{-1,+1\}^N$ the \emph{canonical answer} is $A_0,B_1^{s_1},A_1,\dots,B_N^{s_N},A_N$, as a set of $2N+1$ labels or as the cycle closed by $A_NA_0$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round,>=Latex,every node/.style={text=black}]
\tikzset{
  anc/.style={rectangle,fill=navy,draw=black,thin,minimum size=4.6pt,inner sep=0pt},
  win/.style={circle,fill=pine,draw=black,thin,inner sep=2.0pt},
  riv/.style={circle,draw=ember,fill=white,line width=1.1pt,inner sep=1.9pt},
  blk/.style={draw=black,line width=0.85pt},
  edge/.style={navy,line width=1.1pt},
  ctrledge/.style={pine,line width=1.65pt},
  chord/.style={navy,dashed,line width=0.95pt},
  refline/.style={black!75,densely dotted,line width=0.9pt},
  testbar/.style={ember,line width=1.15pt}
}
\begin{scope}[xshift=0cm,yshift=0.18cm,scale=0.86]
  \coordinate (A0) at (0,0);
  \coordinate (A1) at (2.85,2.45);
  \coordinate (A2) at (5.70,0);
  \coordinate (L1) at (1.14,2.08);
  \coordinate (R1) at (1.72,1.88);
  \coordinate (L2) at (3.98,1.88);
  \coordinate (R2) at (4.56,2.08);
  \draw[edge] (A0)--(L1) (R2)--(A2)--(A0);
  \draw[ctrledge] (L1)--(A1)--(R2);
  \draw[navy!65,densely dashed,semithick] (A0)--(A1)--(A2);
  \draw[<->,ember,very thick] (2.85,2.62)--(2.85,3.34);
  \node[font=\footnotesize,left=3pt] at (2.85,3.00) {$A_1$};
  \node[font=\footnotesize,right=3pt] at (2.85,3.00) {$x_1$};
  \node[anc,label={[black]below:\footnotesize $A_0$}] at (A0) {};
  \node[anc] at (A1) {};
  \node[anc,label={[black]below:\footnotesize $A_2$}] at (A2) {};
  \node[win,label={[black,yshift=1pt]above left:\scriptsize $B_1^+$}] at (L1) {};
  \node[riv] at (R1) {};
  \node[riv] at (L2) {};
  \node[win,label={[black,yshift=1pt]above right:\scriptsize $B_2^-$}] at (R2) {};
  \foreach \p in {(0.48,0.58),(2.35,2.14),(3.35,2.14),(5.22,0.58)} {
    \fill[white] \p circle (3.0pt);
    \draw[blk] \p++(-2.0pt,-2.0pt)--++(4.0pt,4.0pt) \p++(-2.0pt,2.0pt)--++(4.0pt,-4.0pt);
  }
  \node[font=\scriptsize] at (1.82,0.88) {span $1$};
  \node[font=\scriptsize] at (1.82,0.44) {$s_1=+1$};
  \node[font=\scriptsize] at (3.88,0.88) {span $2$};
  \node[font=\scriptsize] at (3.88,0.44) {$s_2=-1$};
  \node[font=\small] at (2.85,-0.90) {(a) Two spans share anchor $A_1$};
\end{scope}

\begin{scope}[xshift=6.00cm,yshift=0.18cm,scale=0.92]
  \coordinate (AL) at (0.35,1.00);
  \coordinate (AR) at (7.75,0.04);
  \coordinate (W)  at (3.25,3.08);
  \coordinate (R)  at (4.85,1.44);
  \coordinate (CL) at (1.55,1.18);
  \coordinate (CR) at (6.55,0.52);

  \draw[refline] (0.05,0.32)--(8.08,0.32);

  \draw[chord] (AL)--(AR);

  \draw[edge] (AL)--(W);
  \draw[ctrledge] (W)--(AR);

  \draw[black,semithick] (0.12,0.32)--(0.12,1.00) (0.04,0.32)--(0.20,0.32) (0.04,1.00)--(0.20,1.00);
  \node[font=\footnotesize,left=1pt] at (0.04,0.66) {$x$};
  \draw[black,semithick] (7.98,0.04)--(7.98,0.32) (7.90,0.04)--(8.06,0.04) (7.90,0.32)--(8.06,0.32);
  \node[font=\footnotesize,right=1pt] at (8.06,0.18) {$y$};

  \draw[black!65,densely dotted,semithick] (3.25,0.88)--(3.25,2.98);
  \draw[black!65,densely dotted,semithick] (4.85,0.88)--(4.85,1.32);
  \draw[<->,black,semithick] (3.25,0.96)--(4.85,0.96)
    node[pos=0.27,above=0.5pt,font=\footnotesize,text=black] {$u$};

  \draw[testbar] (1.55,1.28)--(1.55,1.86069) (1.42,1.86069)--(1.68,1.86069);
  \draw[testbar] (4.85,1.54)--(4.85,1.99911) (4.72,1.99911)--(4.98,1.99911);
  \draw[testbar] (6.55,0.62)--(6.55,0.85067) (6.42,0.85067)--(6.68,0.85067);

  \draw[->,navy,thick] (1.08,2.42)--(1.82,2.10);
  \node[font=\scriptsize,align=center,anchor=south] at (0.95,2.44) {$C_i^+$ below\\$A_{i-1}B_i^+$};

  \draw[->,pine,thick] (6.38,2.30)--(5.68,1.52);
  \node[font=\scriptsize\bfseries,align=center,anchor=south] at (6.52,2.32) {$B_i^-$ and $C_i^-$\\below $B_i^+A_i$};

  \node[anc,label={[black,yshift=1pt]above left:\footnotesize $A_{i-1}$}] at (AL) {};
  \node[anc,label={[black,yshift=-1pt]below:\footnotesize $A_i$}] at (AR) {};
  \node[win,label={[black,yshift=1pt]above:\footnotesize $B_i^+$ (winner)}] at (W) {};
  \node[riv] at (R) {};
  \node[font=\footnotesize,anchor=east] at (4.74,1.44) {$B_i^-$};

  \draw[blk] (CL)++(-2.3pt,-2.3pt)--++(4.6pt,4.6pt) (CL)++(-2.3pt,2.3pt)--++(4.6pt,-4.6pt);
  \node[font=\footnotesize,anchor=west] at (1.68,1.22) {$C_i^+$};
  \draw[blk] (CR)++(-2.3pt,-2.3pt)--++(4.6pt,4.6pt) (CR)++(-2.3pt,2.3pt)--++(4.6pt,-4.6pt);
  \node[font=\footnotesize,anchor=east] at (6.39,0.68) {$C_i^-$};

  \draw[refline] (-0.15,-0.34)--(0.45,-0.34);
  \node[font=\scriptsize,anchor=west] at (0.50,-0.34) {nominal line $\ell_i$};
  \draw[chord] (3.20,-0.34)--(3.90,-0.34);
  \node[font=\scriptsize,anchor=west] at (3.95,-0.34) {realized chord $A_{i-1}A_i$};

  \node[font=\small] at (4.05,-0.84) {(b) Span $i$ when $B_i^+$ wins alone ($s_i=+1$)};
\end{scope}
\end{tikzpicture}
\caption{When is the filled disk the only upper hull vertex between consecutive squares (one span)? Squares mark anchors, open circles mark rivals and crosses mark blockers. In~(a), spans 1 and 2 share the displacement $x_1$ of $A_1$. In~(b), the anchors have heights $x>0$ and $y<0$ relative to the dotted line~$\ell_i$ through their centres. The fixed local abscissas of the candidates differ by $u$. First check that $B_i^+$ lies above the dashed chord joining the anchors. Then follow each bar to its solid edge. The left cross $C_i^+$ must lie below $A_{i-1}B_i^+$. The thicker green edge $B_i^+A_i$ gives two tests. Both the rival $B_i^-$ (open circle) and the blocker $C_i^-$ (right cross) must lie below it.}
\label{fig:span}
\end{figure}

\begin{lemma}\label{lem:geom}
Allow any finite set of internal sites at distinct nominal abscissas inside each span. Suppose a realization preserves the left-to-right order of all abscissas while shifting every normalized abscissa by at most $\epsilon > 0$. For every span $1 \le i \le N$ and every site $(X, Y)$ in span~$i$ including both anchors $A_{i-1}$ and $A_i$, assume the residual height relative to span~$i$'s extended affine line $\ell_i$ at the realized abscissa satisfies $|Y - \ell_i(X/W)| \le 2h$. (Each interior anchor $A_j$, $1 \le j \le N-1$, thus obeys two bounds, one for $\ell_j$ and one for $\ell_{j+1}$.) Assume every internal site has normalized horizontal distance at least $s_0$ from both anchors of its span nominally and at least $s_{\min}$ after displacement, where $0 < s_{\min} \le s_0 \le 1/2$. If
\[
 \frac{4h}{s_{\min}} < M \qquad\text{and}\qquad M(N - 1)(s_0 - 2\epsilon) > 4h,
\]
then the global upper hull is the concatenation of the $N$ local upper hulls with a strict clockwise turn at every interior anchor $A_1,\dots,A_{N-1}$, and the lower hull is the single edge $A_0 A_N$.
\end{lemma}

\begin{proof}
The preserved order keeps $A_0$ leftmost and $A_N$ rightmost. The second inequality gives $\epsilon<s_0/2\le1/4$, so every span has width at least $1-2\epsilon>1/2\ge s_{\min}$. Each local upper edge incident to an anchor, even a chord, runs at least $s_{\min}$ horizontally. Its endpoints lie within $2h$ vertically of the same line $\ell_i$. Its slope therefore differs from $-M(2i-1)$ by at most $4h/s_{\min}<M$. At an interior anchor $A_i$ the incoming slope exceeds $-2Mi$ and the outgoing slope is smaller than $-2Mi$. Thus the concatenation is concave with a strict clockwise turn at each interior anchor. It is the global upper hull because all sites lie on or below it.

For the lower hull, shear vertically by adding $MN(X/W)$ to every ordinate. The sheared line $\tilde{\ell}_i(t) = \ell_i(t) + MNt$ passes through $(i-1, M(i-1)(N-i+1))$ and $(i, Mi(N-i))$ with slope $M(N - 2i + 1)$ of modulus at most $M(N-1)$. Joined end to end, these $N$ segments form a concave graph over $[0,N]$ that vanishes at both ends and has height $M(N-1)s_0$ at $s_0$ and $N - s_0$. Any site $(X, Y)$ other than $A_0, A_N$ has nominal normalized abscissa $t_0 \in [s_0, N - s_0]$, so $\tilde{\ell}_i(t_0) \ge M(N-1)s_0$ for its span~$i$. Horizontal motion changes $\tilde{\ell}_i$ at that site, $\tilde{\ell}_1$ at $A_0$ and $\tilde{\ell}_N$ at $A_N$ by at most $M(N-1)\epsilon$ each, and all residual heights are at most~$2h$. The site thus lies above the sheared chord $A_0 A_N$ by at least $M(N-1)(s_0 - 2\epsilon) - 4h > 0$.
\end{proof}

\paragraph{Which sites can prevent a lone left win?}
To isolate the vertical interaction, freeze all abscissas at their nominal values and draw independent vertical displacements from the vertical marginal distribution function~$F$ of $Z_i$, whose density $g$ exists by Fubini's theorem~\cite[Theorem~1.7.2]{durrett}. We call this setup the \emph{vertical model}. Drop the index~$i$ on $(u, d)$ and write $x, y, z$ for the vertical displacements of $A_{i-1}, A_i, B_i^+$, so their residual heights are $x, y, h + d + z$.

For the spans with just four internal sites (Section~\ref{sec:applications}), trace the proposed upper hull $A_{i-1}B_i^+A_i$ in Fig.~\ref{fig:span}(b). First, $B_i^+$ must lie above the chord $A_{i-1}A_i$, so $h+d+z>\frac{1+u}{2}x+\frac{1-u}{2}y$. The edge $A_{i-1}B_i^+$ must pass above $C_i^+$. The edge $B_i^+A_i$ must pass above both $B_i^-$ and $C_i^-$. Together these tests are necessary and sufficient for a lone left win up to probability-zero ties.

Horizontally, $B_i^-$ lies at fraction $2u/(1+u)$ from $B_i^+$ towards $A_i$, while $C_i^+$ and $C_i^-$ lie at fractions $a_+ = r/(1-u)$ and $a_- = r/(1+u)$ from their anchors towards $B_i^+$. With $\varphi = 2u/(1+u)$, for instance, edge $B_i^+A_i$ has residual height $h + d + z + \varphi(y - h - d - z)$ at the abscissa of $B_i^-$. Subtracting the nominal height $h - d$ of $B_i^-$ bounds its displacement. The same computation applies to $C_i^\pm$ with nominal height $rh - c$, so the vertical displacements at the three bars of Fig.~\ref{fig:span}(b) must fall below
\begin{equation}\label{eq:thresholds}
\begin{aligned}
 B_i^- &:\quad z + 2d + \frac{2u}{1+u}(y - h - d - z), \\
 C_i^\pm &:\quad c + (1 - a_\pm)X + a_\pm(z + d) + (a_\pm - r)h,
 \qquad X = \begin{cases} x & (+), \\ y & (-). \end{cases}
\end{aligned}
\end{equation}
Notice that $y$ enters both thresholds for edge $B_i^+A_i$. Conditional on $x, y, z$, the rival and both blockers move independently, so their probabilities multiply. Integrating over the displacement~$z$ of the winner gives the conditional probability of a lone left win,
\[
 K_i^+(x, y) = \int \one_{\{\text{chord test}\}}\,F(b_B)F(b_+)F(b_-)\dd F(z), \qquad \dd F(z) = g(z)\,\dd z,
\]
where $b_B, b_+, b_-$ are the thresholds in~\eqref{eq:thresholds} for $B_i^-, C_i^+, C_i^-$. For power-tail laws, Section~\ref{sec:tails} adds auxiliary sites to each span, with one more test and factor for each.

\paragraph{Shared anchor heights and operator products.}
Let $K_i^-(x,y)$ be the conditional probability of a lone right win. Think of $K(x,y)$ as a matrix entry, with integration in place of summation. On the real space $L^2(\mathrm{d}F)$ of square-integrable functions, $(Kf)(x)=\int K(x,y)f(y)\dd F(y)$. Use $\ip{f}{\psi}=\int f\psi\dd F$, $\norm{f}=\sqrt{\ip{f}{f}}$ and the constant function $\one$. Given the anchor displacements $x_0,\ldots,x_N$, wins in different spans are independent. Thus in the vertical model
\begin{equation}\label{eq:chain-product}
 \int \prod_{i=1}^N K_i^{s_i}(x_{i-1}, x_i) \prod_{j=0}^N \dd F(x_j)
 = \ip{\one}{K_1^{s_1} \cdots K_N^{s_N} \one}.
\end{equation}
Under Lemma~\ref{lem:geom}, local wins determine the canonical hull in both conventions. For our layouts, Condition~1 of Theorem~\ref{thm:criterion} bounds the error in using the ideal product for the planar probability $p_s$ at perturbed centres. In Fig.~\ref{fig:span}(a), $(K_2^-\one)(x_1)$ gives the last win probability at height $x_1$. Applying $K_1^+$ multiplies by the first win probability and averages over $x_1$.

For the vertical beta-disk model take $h=16$ and $d=c=0$. The chord test always passes. As $u\to0$, the higher candidate passes the rival test with probability tending to~$1$. By symmetry a specified candidate is higher with probability~$1/2$. Letting $r\to0$ then makes each blocker compare only with its adjacent anchor, so the kernel tends to $F(x)F(y)/2$. Since $F(X)$ is uniform on $[0,1]$ for $X$ with distribution function $F$, $\int F^k\dd F=1/(k+1)$. Each end anchor contributes $1/2$ and each shared anchor $1/3$. In Fig.~\ref{fig:share}, sharing raises the three-span probability from $(1/8)^3=1/512$ to $(1/2)^3(1/2)^2(1/3)^2=1/288$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round,>=Latex,every node/.style={text=black}]
\tikzset{
  anc/.style={rectangle,fill=navy,draw=black,thin,minimum size=4.6pt,inner sep=0pt}
}
\begin{scope}[shift={(0,0.08)}]
  \foreach \j in {0,1,2,3} {
    \coordinate (A\j) at (1.72*\j,1.25);
    \node[anc,label={[black]above:$x_{\j}$}] at (A\j) {};
  }
  \foreach \j/\k in {0/1,1/2,2/3} {
    \draw[navy,semithick] (A\j)--(A\k);
    \node[font=\footnotesize,above=3pt] at ($(A\j)!0.5!(A\k)$) {$1/2$};
  }
  \draw[pine,thick] (0.58,0.88)--(0.28,0.40);
  \draw[pine,thick] (1.14,0.88)--(1.45,0.40);
  \draw[pine,thick] (2.30,0.88)--(1.99,0.40);
  \draw[pine,thick] (2.86,0.88)--(3.17,0.40);
  \draw[pine,thick] (4.02,0.88)--(3.71,0.40);
  \draw[pine,thick] (4.58,0.88)--(4.88,0.40);
  \node[font=\footnotesize\bfseries] at (0.28,0.18) {$F(x_0)$};
  \node[font=\footnotesize\bfseries] at (1.72,0.18) {$F(x_1)^2$};
  \node[font=\footnotesize\bfseries] at (3.44,0.18) {$F(x_2)^2$};
  \node[font=\footnotesize\bfseries] at (4.88,0.18) {$F(x_3)$};
  \draw[decorate,decoration={brace,mirror,amplitude=3.5pt},black,semithick] (-0.08,-0.06)--(0.62,-0.06)
    node[midway,below=4pt,font=\footnotesize] {$1/2$};
  \draw[decorate,decoration={brace,mirror,amplitude=3.5pt},black,semithick] (1.32,-0.06)--(2.12,-0.06)
    node[midway,below=4pt,font=\footnotesize] {$1/3$};
  \draw[decorate,decoration={brace,mirror,amplitude=3.5pt},black,semithick] (3.04,-0.06)--(3.84,-0.06)
    node[midway,below=4pt,font=\footnotesize] {$1/3$};
  \draw[decorate,decoration={brace,mirror,amplitude=3.5pt},black,semithick] (4.54,-0.06)--(5.24,-0.06)
    node[midway,below=4pt,font=\footnotesize] {$1/2$};
  \node[font=\small] at (2.58,-1.18) {(a) One integral per anchor};
\end{scope}

\begin{scope}[shift={(6.60,-0.40)},scale=1.55]
  \fill[tint] (0,0) rectangle (0.5,0.5);
  \draw[navy,thick] (0,0) rectangle (0.5,0.5);
  \draw[black!75,dashed,semithick] (0,1)--(1,1)--(1,0);
  \draw[->,black,semithick] (-0.06,0)--(1.16,0);
  \draw[->,black,semithick] (0,-0.06)--(0,1.16);
  \node[font=\footnotesize,below left=1pt] at (0,0) {$0$};
  \node[font=\footnotesize,below=1pt] at (0.5,0) {$1/2$};
  \node[font=\footnotesize,below=1pt] at (1,0) {$1$};
  \node[font=\footnotesize,left=1pt] at (0,0.5) {$1/2$};
  \node[font=\footnotesize,left=1pt] at (0,1) {$1$};
  \node[font=\footnotesize] at (0.25,0.25) {$1/4$};

  \node[font=\scriptsize\bfseries,align=center] at (0.52,1.42) {Product of means\\[-1.5pt]$(1/2)(1/2)$};
\end{scope}
\node[font=\small] at (7.40,-1.10) {(b) Independent};

\begin{scope}[shift={(9.85,-0.40)},scale=1.55]
  \fill[mint] (0,0) -- plot[domain=0:1,samples=40] (\x,{\x*\x}) -- (1,0) -- cycle;
  \draw[pine,very thick] plot[domain=0:1,samples=40] (\x,{\x*\x});
  \draw[black!75,dashed,semithick] (0,1)--(1,1)--(1,0);
  \draw[->,black,semithick] (-0.06,0)--(1.16,0) node[right,font=\footnotesize] {$\vartheta$};
  \draw[->,black,semithick] (0,-0.06)--(0,1.16);
  \node[font=\footnotesize,below left=1pt] at (0,0) {$0$};
  \node[font=\footnotesize,below=1pt] at (1,0) {$1$};
  \node[font=\footnotesize,left=1pt] at (0,1) {$1$};
  \node[font=\footnotesize] at (0.42,0.72) {$\vartheta^2$};
  \node[font=\footnotesize] at (0.79,0.20) {$1/3$};
  \node[font=\scriptsize\bfseries,align=center] at (0.52,1.42) {One shared\\[-1.5pt]height ($1/3$)};
\end{scope}
\node[font=\small] at (10.65,-1.10) {(c) Shared};
\end{tikzpicture}
\caption{In the vertical disk model take $h=16$, $c=d=0$ and let $u,r\to0$. Two blocker tests at the same anchor then pass together with limiting probability $1/3$. In~(a), a specified candidate is higher with chance $1/2$ (top labels). Each blocker passes with probability $F(x)$ given the anchor height $x$, so each end contributes $F$ once and each shared anchor twice. In~(b), independent heights would give a product of two averages, $(1/2)^2=1/4$. In~(c), the same height gives $\int_0^1\vartheta^2\dd\vartheta=1/3$ since the percentile rank $\vartheta=F(x)$ is uniform on $[0,1]$.}
\label{fig:share}
\end{figure}

\paragraph{Allowing horizontal motion and centre perturbations.}
Call the displacements \emph{confined} if every $\norm{Z_i}\le R$. Allow centre perturbations up to $\epsilon_0$ per coordinate and total normalized horizontal motion up to $\epsilon\le1/24$. Since $|\ell_i'|<2MN$, the error in residual height relative to vertical motion alone is at most $E_h=\epsilon_0+2MN\epsilon$. For $0<j<N$ the nominal centre of $A_j$ lies on both $\ell_j$ and $\ell_{j+1}$. Under confinement both residual heights have modulus at most $R+E_h$.

Since $0<u_i<1/3$, the chord and each candidate-to-anchor segment have nominal horizontal run above $1/3$. Let $\alpha_0\in[0,1]$ be the nominal interpolation fraction. If the left endpoint, right endpoint and test point move horizontally by $\delta_1,\delta_2,\delta_3$ with $|\delta_j|\le\epsilon$, the fraction changes by
$(\delta_3-(1-\alpha_0)\delta_1-\alpha_0\delta_2)$ divided by the new run. The change is at most $2\epsilon/(1/3-2\epsilon)\le8\epsilon$. Under Lemma~\ref{lem:geom} endpoint heights differ by at most $4h$ in residual coordinates. Allowing $E_h$ for endpoint errors and $E_h$ for the test point thus changes the threshold by at most $2E_h+32h\epsilon$.

The \emph{ideal tests} use~\eqref{eq:thresholds} for Gaussians and beta disks. For power tails Section~\ref{sec:tails} also simplifies interpolation and tests auxiliary sites. Couple each ideal test to its \emph{physical} planar counterpart using the same displacements. Suppose that under confinement disagreement requires $|Y-b_Y|\le e$, where $Y$ is one site's vertical displacement and $b_Y$ depends only on other sites. Dropping confinement enlarges this \emph{strip} event. Conditioning on the other sites fixes $b_Y$ and leaves $Y$ with bounded density $g$, even if its site's coordinates are dependent. Thus
\[
 \Prob(\text{disagreement under confinement})
 \le \E\bigl[\Prob(|Y - b_Y| \le e \mid \text{other sites})\bigr]
 \le 2e\norm{g}_\infty.
\]
A union bound over the $O(n)$ tests and confinement failure bounds the total discrepancy.

\section{From geometry to quadratic scores}\label{sec:reduction}

At zero controls all canonical words have the same model weight. We expand~\eqref{eq:chain-product} to second order and use height shifts to cancel the bias in each sign $s_i$. Section~\ref{sec:weights} chooses horizontal shifts so the remaining terms in $s_i s_j$ encode $-\Delta^2$ on alternating groups.

Let $a_1,\dots,a_m$ ($m \ge 2$) be the positive integers of a \Part{} instance and $A = \sum_i a_i$. Each integer gets a block of $D$ spans. The first $L$ of them form an alternating group, with $L$ chosen in Section~\ref{sec:weights}, and the other $D - L$ stay unshifted. We add $J$ unshifted buffer spans at each end to damp end effects. The integers $b \ge 2$ and $H_0 \ge 1$ depend only on the law. Set
\begin{equation}\label{eq:scales}
\begin{aligned}
 p &= H_0\bigl(m + \lceil\log_2(A+1)\rceil + 1\bigr), & D &= p^{b+6}, & Q &= p^{b+10}, \\
 t &= 2^{-Q}, & J &= \lceil Q/1000 \rceil, & N &= 2J + mD.
\end{aligned}
\end{equation}
The parameter $p$ is at most linear in the input length, $A\le2^p$, and eventually $100N\le Q$. Each of the $O(p^{b+1})$ eigenvalues retained under Condition~2 below costs two spans in Section~\ref{sec:weights}. Thus $L=O(p^{b+1})=o(D)$. Crucially, $pD=o(Q)$ makes the error $t^{1/4}=2^{-Q/4}$ negligible next to the score gap $2^{-pD/4}$ of Lemma~\ref{lem:weights}. A large $H_0$ makes all bounds hold for every input, with $N,Q$ still polynomial.

Two \emph{controls} govern the candidates in span~$i$: a vertical shift $d_i$ giving nominal heights $h \pm d_i$, and a separation control $v_i$ setting $u_i = v_i$ for the Gaussian and disk laws and $u_i = v_i/h$ for power tails. At precision~$p$, a chain length $N$ and rational control vectors $v, d \in \Q^N$ are \emph{admissible} if $2 \le N \le Q/100$, $v_i \in \{0\} \cup [t^2, 3t]$, and $|d_i| \le t$. At $v_i = 0$ the ideal tests use $u_i = 0$, and the tiny separation kept in the planar layout is part of the error in Condition~1.

In our constructions the ideal tests define bounded operators $K^\pm_{v,d}$ on $L^2(\mathrm{d}F)$ for real $|v|,|d|\le3t$. We use the operator norm $\norm{K}=\sup_{\norm{f}=1}\norm{Kf}$. By Fubini's theorem, the \emph{adjoint} $K^*$, defined by $\ip{f}{K\psi} = \ip{K^* f}{\psi}$, has the transposed kernel $K(y,x)$. In local coordinates, reflection swaps anchors and candidates and replaces $d$ by $-d$, giving $K^-_{v,d}=(K^+_{v,-d})^*$. At zero controls the ideal candidate centres coincide but the displacements remain independent. By exchangeability, $K=K^+_{0,0}=K^-_{0,0}=K^*$. Define
\[
 \nu = \norm{K}, \qquad T = \frac{K}{\nu}, \qquad
 S + V = \nu^{-1}\partial_v K^+_{0,0}, \qquad H = \nu^{-1}\partial_d K^+_{0,0},
\]
where $S = S^*$ and $V = -V^*$ are the self-adjoint and skew-adjoint parts of $\nu^{-1}\partial_v K^+_{0,0}$ (a limit in operator norm), like $(X \pm X^\top)/2$ for a square matrix~$X$. In our models $H = H^*$, because at $v = 0$ the comparisons are symmetric in $x$ and $y$ for every~$d$. Differentiating the reflection identity at $(0, 0)$ replaces $S + V$ by $S - V$ and $H$ by $-H$. For $s = \pm1$ this gives, to first order,
\[
 \nu^{-1}K^s_{v,d} \approx T + v(S + sV) + sdH.
\]
\paragraph{What repeated spans do.}
For a symmetric matrix one can follow each eigenvector separately through a long product. The same argument works here. We call $K$ positive semidefinite if $K=K^*$ and $\ip{f}{Kf}\ge0$ for every $f$. We require $K$ to be positive semidefinite and \emph{compact}, that is, a limit in operator norm of finite-rank operators~\cite[Section~5.2]{teschl}. Entrywise positivity is a separate property.

We use the following form of the spectral theorem~\cite[Theorem~6.6]{teschl}. For $\nu>0$ the compact self-adjoint operator $T=K/\nu$ has orthonormal eigenfunctions $f_0,f_1,\dots$ for its positive eigenvalues $1=\lambda_0\ge\lambda_1\ge\cdots$, finitely many or tending to zero. An orthonormal basis of the null space $\ker T$ completes the system. For $r\ge1$,
\[
 T^r f=\ip{f_0}{f}f_0+\sum_{\ell\ge1}\lambda_\ell^r\ip{f_\ell}{f}f_\ell .
\]
Hence $r$ unshifted spans keep the component along $f_0$ and shrink the orthogonal remainder by a factor at most $\beta^r$, where $\beta=\lambda_1$. This explains the end buffers.

Why is the interaction negative? Replace the outer powers of $T$ for now by projection onto $f_0$. A single $V$ gives $\ip{f_0}{Vf_0}=0$. With $\tau=j-i-1$ spans between two shifts, $V^*=-V$ gives $\ip{f_0}{VT^\tau Vf_0}=-\ip{Vf_0}{T^\tau Vf_0}\le0$. For $f_0=(1,0)^\top$, $T=\bigl(\begin{smallmatrix}1&0\\0&\beta\end{smallmatrix}\bigr)$ and $V=\bigl(\begin{smallmatrix}0&-q\\q&0\end{smallmatrix}\bigr)$ this is $-q^2\beta^\tau$. In general the $f_1$ component contributes $-\ip{f_1}{Vf_0}^2\beta^\tau$. Thus if $\beta>0$ and $\ip{f_1}{Vf_0}\ne0$, some interaction survives at every distance.

A \emph{labelled layout} rule gives distinct labels to the $N+1$ anchors and $2N$ candidates and may add blockers and auxiliary sites. In the canonical list of Section~\ref{sec:chain}, $B_i^+$ occurs exactly when $s_i=+1$ under either convention.

Condition~1 below has two jobs. It excludes all noncanonical modes and estimates the probability of every canonical answer. Without the first guarantee, a different answer could beat or tie the best canonical one. Conditions~2 and~3 provide the spectral separation and the response to the two shifts. Condition~4 makes the necessary numerical data accessible. At each precision $p$ the same operator family and finite description must work for \emph{all} admissible chains. Typed inputs include correctly encoded values outside the admissible ranges. A $1/2$-H\"older bound allows changes at most proportional to the square root of the distance.

\begin{theorem}\label{thm:criterion}
Fix an absolutely continuous planar displacement law, a labelled layout rule, integers $b \ge 2$ and $C_0 > 0$, and the placement and numerical algorithms below. Put $Q = p^{b+10}$ and $t = 2^{-Q}$. All algorithms must run in polynomial time on their entire typed input domains, with $p$ and indices in unary and rationals in binary; outside the admissible ranges below, any output is allowed. Suppose that for every sufficiently large integer~$p$ there exist one family of bounded operators $K^\pm_{v,d}$ on $L^2(\mathrm{d}F)$ ($|v|, |d| \le 3t$, with $K = K^+_{0,0} = K^-_{0,0}$) and one finite-dimensional rational description in Condition~4 (both fixed before $N$, controls, perturbations, and convention are chosen) satisfying all four conditions simultaneously for every $2 \le N \le Q/100$, all admissible rational controls $v, d \in \Q^N$ ($v_i \in \{0\} \cup [t^2, 3t]$, $|d_i| \le t$), all simultaneous centre perturbations within $\epsilon_0$, and either convention:
\begin{enumerate}
\item \emph{Geometry.} From $(p, N, v, d)$, the layout algorithm outputs $n \ge N$ rational centres, both candidate labels $(B_i^+, B_i^-)$ for each span, and a positive rational tolerance $\epsilon_0 \ge 2^{-r(p)}$ for a fixed polynomial $r(p)$ independent of the bit lengths of $v, d$. The canonical label lists are fixed before perturbation. Move every centre coordinate simultaneously by at most $\epsilon_0$. Under either convention, (i) every mode at the perturbed centres is equivalent to a canonical answer for some $s \in \{-1,+1\}^N$; and (ii) writing $p_s$ for the exact probability of the canonical answer for~$s$ at the perturbed centres, every word $s \in \{-1,+1\}^N$ satisfies
\[
 \bigl|p_s - \ip{\one}{K^{s_1}_{v_1,d_1} \cdots K^{s_N}_{v_N,d_N} \one}\bigr| \le 2t^5.
\]

\item \emph{Spectrum.} $K$ is compact and positive semidefinite with $1/8 \le \nu \le 1/2$. List the eigenvalues of $T = K/\nu$ nonincreasingly with multiplicity starting at $\lambda_0 = 1$ (appending zeros if finite), put $\beta = \lambda_1$, choose orthonormal eigenfunctions $f_j$ for the positive eigenvalues, and set $L_p = C_0(p+2)^{b+1}$. Require
\[
 \ip{\one}{f_0}^2 \ge \frac{1}{2}, \qquad \beta \le 2^{-5000}, \qquad
 \sum_{\ell \ge 1} \lambda_\ell < \frac{1}{100}, \qquad \lambda_{L_p} \le 2^{-p-2},
\]
together with a positive lower bound on $\beta - \lambda_2$ uniform in~$p$.

\item \emph{Response.} The reflection identity $K^-_{v,d} = (K^+_{v,-d})^*$ holds (so $K = K^*$ is self-adjoint). At every point of $[-3t, 3t]^2$ (including its boundary), both two-sided partial derivatives $\partial_v K^+_{v,d}$ and $\partial_d K^+_{v,d}$ exist, have operator norms bounded by $\poly(p)$, and are jointly $1/2$-H\"older in operator norm with constant $\poly(p)$ for the sum distance $|v - v'| + |d - d'|$. Require $H = H^*$ and positive lower bounds on $|\ip{f_1}{V f_0}|$ and $\ip{f_0}{H f_0}$ uniform in~$p$.

\item \emph{Computation.} At precision~$p$, fixed before $N$ and the controls are chosen:
\begin{enumerate}
\item[(a)] an algorithm computes rational estimates $\widehat{\lambda}_1,\dots,\widehat{\lambda}_{L_p}$ of $\lambda_1,\dots,\lambda_{L_p}$ to error $t^5$;
\item[(b)] an algorithm outputs a rational vector $\widehat{e}$ and four rational matrices in one linearly independent finite basis of a subspace of $L^2(\mathrm{d}F)$ (extended by zero on the orthogonal complement), approximating $\one, K, \nu S, \nu V, \nu H$ in vector or operator norm on all of $L^2(\mathrm{d}F)$ to error $t^{12}$, and an exact rational evaluator computes any word of length at most $N$ in those four approximants between two copies of $\widehat{e}$ (empty word acting as identity);
\item[(c)] writing $\widehat{K}$ for the approximant to $K$ and $\overline{K}_v = (K^+_{v,0} + K^-_{v,0})/2$, an algorithm evaluates $\ip{(\widehat{K}^*)^{i-1}\widehat{e}}{\overline{K}_{v_i}\,\widehat{K}^{N-i}\widehat{e}}$ to error $t^{12}$ for every admissible $N$, $v$, and $1 \le i \le N$.
\end{enumerate}
\end{enumerate}
Then the search and threshold-promise conclusions of Theorems~\ref{thm:main} and~\ref{thm:decision} hold for this displacement law and every fixed invertible linear image of it whose matrix entries are computable in polynomial time in the requested precision.
\end{theorem}

We chose $2^{-5000}$ so that $\beta^J \le t^5$ over a buffer, as $J \ge Q/1000$. Condition~4(c) covers single shifted spans, where linearizing in~$v$ is too coarse. Sections~\ref{sec:expansion}, \ref{sec:weights} and~\ref{sec:linear-gp} prove the theorem.

\subsection{Perturbation expansion and cancelling the linear bias}\label{sec:expansion}

Choose weights $w_i\in\{0\}\cup[2^{-O(p^{b+2})},2]$, zero on the $J$ spans at each end. A span is \emph{used} if $w_i>0$. Unused spans have $v_i=d_i=0$, contributing $T$ after normalization. Given rational estimates $\widehat w_i$ within $t^3$ preserving zeros, set $v_i=t\widehat w_i$, admissible for large $p$. Write $\Op(\xi)$ for a bound of $\poly(p)\,\xi$ in modulus or norm.

Normalize by $P_0 = \ip{\one}{K^N\one} = \nu^N Z$, where $Z = \ip{\one}{T^N\one} \ge \ip{\one}{f_0}^2 \ge 1/2$. Since $\nu \ge 2^{-3}$ and $100N \le Q$, we have $P_0 \ge 2^{-3N-1} \ge t^{1/20}$. To expand the product, replace one copy of $T$ by $X$, or two copies by $X,Y$. We write the resulting normalized values as
\[
 [X]_i = \frac{\ip{\one}{T^{i-1} X T^{N-i}\one}}{Z}, \qquad
 [X, Y]_{ij} = \frac{\ip{\one}{T^{i-1} X T^{j-i-1} Y T^{N-j}\one}}{Z}
 \qquad (i < j).
\]
In Fig.~\ref{fig:spectrum}, the two boxes mark the positions where we insert $V$. By the spectral theorem, $T^r$ differs from the projection onto~$f_0$ in operator norm by at most $\beta^r$. For used spans $i\le j$ ($j=i$ for a single insertion), $i-1,N-j\ge J$, so each end supplies $T^r\one=\ip{\one}{f_0}f_0+e_r$ with $\norm{e_r}\le\beta^J\le 2^{-5000J}\le t^5$. The two copies of $\ip{\one}{f_0}$ cancel the normalization up to $\ip{\one}{f_0}^2/Z=1+O(t^5)$. Thus such insertions of norm $\poly(p)$ satisfy
\begin{equation}\label{eq:proj-approx}
 [X]_i = \ip{f_0}{X f_0} + \Op(t^5), \qquad
 [X, Y]_{ij} = \ip{f_0}{X T^{j-i-1} Y f_0} + \Op(t^5).
\end{equation}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round,>=Latex,every node/.style={text=black}]
\tikzset{
  op/.style={draw=pine,fill=mint,thick,minimum width=0.50cm,minimum height=0.44cm,inner sep=1pt,font=\small\bfseries,text=black},
  pow/.style={font=\small,inner sep=2pt,text=black},
  mask/.style={fill=white,inner sep=2pt,text=black}
}
\node[font=\small] (endL) at (0,0) {$\langle \mathbf{1},\cdot\rangle / Z$};
\node[pow] (TL) at (1.95,0) {$T^{i-1}$};
\node[op]  (Vi) at (3.65,0) {$V$};
\node[pow] (TM) at (5.55,0) {$T^{\tau}$};
\node[op]  (Vj) at (7.45,0) {$V$};
\node[pow] (TR) at (9.35,0) {$T^{N-j}$};
\node[font=\small] (endR) at (11.15,0) {$\mathbf{1}$};

\node[font=\footnotesize\bfseries] at (-.33,.52) {pair coefficient};
\node[font=\footnotesize\bfseries] at (11.32,.52) {start here};
\draw[->,navy,thick] (endR)--(TR);
\draw[->,navy,thick] (TR)--(Vj);
\draw[->,navy,thick] (Vj)--(TM);
\draw[->,navy,thick] (TM)--(Vi);
\draw[->,navy,thick] (Vi)--(TL);
\draw[->,navy,thick] (TL)--(endL);

\node[font=\footnotesize,above=3pt] at (TL) {$i-1 \ge J$};
\node[font=\footnotesize,above=4.6pt] at (Vi) {span $i$};
\node[font=\footnotesize,above=3pt] at (TM) {$\tau = j-i-1$};
\node[font=\footnotesize,above=4.6pt] at (Vj) {span $j$};
\node[font=\footnotesize,above=3pt] at (TR) {$N-j \ge J$};

\draw[black!60,dashed,semithick] (Vi.south)--(3.65,-0.50);
\draw[black!60,dashed,semithick] (Vj.south)--(7.45,-2.36);

\node[font=\footnotesize\bfseries] at (0.85,-0.74) {after projection};
\node[font=\footnotesize\bfseries] at (4.65,-0.74) {$\langle V^* f_0,\, T^{\tau} V f_0 \rangle$};
\node[mask,font=\footnotesize\bfseries] at (7.45,-0.74) {$V f_0$};
\draw[navy,semithick] (2.85,-0.98)--(6.45,-0.98);

\node[font=\footnotesize] at (0.85,-1.32) {$0$};
\node[font=\footnotesize] at (4.65,-1.32) {$\langle 0,\,0\rangle$};
\node[mask,font=\footnotesize] at (7.45,-1.32) {$0$};
\node[font=\footnotesize,anchor=west] at (8.25,-1.32) {leading direction $f_0$};

\node[font=\footnotesize] at (0.85,-1.92) {$-c_\ell^2 \lambda_\ell^{\tau}$};
\node[font=\footnotesize] at (4.65,-1.92) {$\langle -c_\ell f_\ell,\, c_\ell \lambda_\ell^{\tau} f_\ell\rangle$};
\node[mask,font=\footnotesize] at (7.45,-1.92) {$c_\ell f_\ell$};
\node[font=\footnotesize,anchor=west] at (8.25,-1.92) {$T f_\ell = \lambda_\ell f_\ell$, $\ell \ge 1$};

\node[font=\footnotesize] at (0.85,-2.52) {$-\mathbf{1}_{\{\tau=0\}}\|\psi_\perp\|^2$};
\node[font=\footnotesize] at (4.65,-2.52) {$\langle -\psi_\perp,\, 0^{\tau} \psi_\perp\rangle$};
\node[mask,font=\footnotesize] at (7.45,-2.52) {$\psi_\perp$};
\node[font=\footnotesize,anchor=west] at (8.25,-2.52) {$T \psi_\perp = 0$ ($\ker T$)};

\foreach \y in {-1.32,-1.92,-2.52} {
  \draw[->,pine,thick] (6.95,\y)--(6.02,\y);
  \draw[->,black,semithick] (3.20,\y)--(2.12,\y);
}
\end{tikzpicture}
\caption{How do choices at $i$ and $j$ interact? Start on the right with $\mathbf1$. Each ordinary span applies $T$. Each box applies the part $V$ of the first derivative that changes sign with the choice. On the left, average over the first anchor and divide by~$Z$ to obtain $[V,V]_{ij}$. Replacing outer powers by projections onto $f_0$ costs $\Op(t^5)$. The rows split $Vf_0$ into components, with $c_\ell=\ip{f_\ell}{Vf_0}$. Since $V^*=-V$, the first vanishes and the others enter with a minus sign. The $\tau$ intervening spans multiply $f_\ell$ by $\lambda_\ell^\tau$. One step erases $\psi_\perp=\operatorname{proj}_{\ker T}(Vf_0)$, so the last row matters only for adjacent boxes ($\tau=0$, $0^0=1$).}
\label{fig:spectrum}
\end{figure}

Set $d_i=0$ for now. In span $i$ write $K^{s_i}_{v_i,0}/\nu=T+X_i$. Each $\norm{X_i}$ is at most $B(p)t$ for a polynomial $B$ by Condition~3. We can choose $k$ positions for the $X_i$ in $\binom Nk\le N^k$ ways. Since $\norm{T}=1$ and $Z\ge1/2$, all terms with at least three replacements together cost at most $2\sum_{k\ge3}(NB(p)t)^k=\Op(t^3)$.

\emph{One replacement.}
By reflection, the symmetric part of $X_i$ is $\overline K_{v_i}/\nu-T$. Its skew-adjoint part has zero quadratic form on $f_0$. Applying~\eqref{eq:proj-approx} to that part divided by $t$ bounds its contribution by $\Op(t^6)$. We keep the full symmetric part in the formula and use Condition~4(c) for its numerical evaluation.

\emph{Two replacements.}
Condition~3 gives $X_i=v_i(S+s_iV)+\Op(t^{3/2})$. Indeed, take any two unit vectors and apply the fundamental theorem of calculus to the matrix entry between them. The derivative changes by $\Op(\sqrt u)$ at distance $u$ from zero. Integrating from $0$ to $v_i$ and taking the supremum gives the stated norm error. 

\begin{samepage}
The distinction matters because $t^{3/2}$ is larger than $t^2$. For one replacement the error could hide the signal. In a pair the other factor has norm $\Op(t)$, so the error drops to $\Op(t^{5/2})$ even after summing over polynomially many pairs. Dividing the ideal probability at $d=0$ by $P_0$ therefore gives
\begin{equation}\label{eq:polynomial}
 1 + \sum_{i=1}^N \bigl[\overline{K}_{v_i}/\nu - T\bigr]_i
 + \sum_{1 \le i < j \le N} v_i v_j [S + s_i V,\, S + s_j V]_{ij}
 + \Op(t^{5/2}).
\end{equation}
\end{samepage}

\paragraph{Cancelling the preference for one winner.}
Write $C$ for the constant term and $\gamma_i$ for the coefficient of $s_i$ in~\eqref{eq:polynomial}. A pair $i<j$ contributes $v_iv_j[V,S]_{ij}$ to $\gamma_i$, $v_iv_j[S,V]_{ij}$ to $\gamma_j$, and $v_iv_j[V,V]_{ij}$ to the coefficient of $s_i s_j$. Thus $\gamma_i=\Op(t^2)$ and it vanishes on unused spans.

For a used span, move the candidates vertically by opposite shifts with $d_i=\Op(t^2)$. Integrate the normalized height derivative from $0$ to $d_i$ at fixed $v_i$. It differs from $s_iH$ by $\Op(t^{1/2})$ throughout this interval, by Condition~3. The factor therefore changes by $s_i d_iH+\Op(t^{5/2})$. Any product of this change with another perturbation costs $\Op(t^3)$. The only new term of order $t^2$ is $s_i d_i\kappa_i$, where $\kappa_i=[H]_i=\ip{f_0}{Hf_0}+\Op(t^5)$ is uniformly bounded below by a positive constant. Choose a rational $d_i$ within $t^4$ of $-\gamma_i/\kappa_i$. This leaves bias $\Op(t^4)$ and respects $|d_i|\le t$. One choice of shifts works for every sign list.

To compute the shifts, clear the normalization. For example,
\[
 P_0[H]_i=\ip{\one}{K^{i-1}(\nu H)K^{N-i}\one}.
\]
Condition~4(b) handles such products and the two replacements. Part~(c) handles the single symmetric term in $C$. Replacing one factor at a time costs $\Op(t^{12})$ in each unnormalized product, since at most two operator factors can have norm above one. This is negligible compared with $t^4P_0$ because $P_0\ge t^{1/20}$. Thus we can approximate $C,\gamma_i,\kappa_i$ and round the shifts to the required accuracy.

For used spans $i < j$, set $\tau = j - i - 1$ and $c_\ell = \ip{f_\ell}{V f_0}$ for $\ell \ge 1$ with $\lambda_\ell > 0$ (unrelated to the blocker offset~$c$). For the null space, append an index~$\perp$ with $\lambda_\perp = 0$ and $c_\perp = \norm{\proj_{\ker T}(V f_0)}$, and let $0^0 = 1$. Since $V^* = -V$, the direction~$f_0$ drops out (Fig.~\ref{fig:spectrum}) and
\[
 \ip{f_0}{V T^\tau V f_0}
 = -\ip{V f_0}{T^\tau V f_0}
 = -\sum_{\ell} c_\ell^2 \lambda_\ell^\tau.
\]
The index $\perp$ contributes only for adjacent spans ($\tau = 0$). Here $\sum_\ell c_\ell^2 = \norm{V f_0}^2 = \Op(1)$ and $|c_1|$ has a uniform positive lower bound. Define the quadratic score
\begin{equation}\label{eq:score}
 E(s) = -\sum_{1 \le i < j \le N} s_i s_j w_i w_j \sum_{\ell} c_\ell^2 \lambda_\ell^{j-i-1}.
\end{equation}
For three consecutive spans of weight~$1$ with local signs $s_1,s_2,s_3$, the $\ell=1$ contribution from their three pairs is $-c_1^2(s_1s_2 + s_2s_3 + \beta s_1s_3)$. It is largest for $(+,-,+)$ and $(-,+,-)$, so adjacent winners tend to alternate.

Replacing outer powers by projections via~\eqref{eq:proj-approx} and $v_i$ by $t w_i$ (using $|v_i - t w_i| \le t^4$) in the quadratic part of~\eqref{eq:polynomial} costs $\Op(t^5)$, so Condition~4 evaluates $P_0(C + t^2 E(s))$ to error $t^4$. With the physical error $2t^5/P_0 \le 2t^{99/20}$ from Condition~1(ii), we get for all $s \in \{-1,+1\}^N$ that
\begin{equation}\label{eq:margin}
 \left|\frac{p_s}{P_0} - C - t^2 E(s)\right| \le t^{9/4}.
\end{equation}
By Condition~1(i), any mode is canonical with some sign list~$s$. For every $s'$ we have $p_s\ge p_{s'}$. Applying~\eqref{eq:margin} twice and dividing by $t^2$ gives $E(s') - E(s) \le 2t^{1/4}$. For large $p$, this loss is below the decoding margin $2^{-pD/4}$ of Lemma~\ref{lem:weights}.

\section{Compensating for distance along the chain}\label{sec:weights}

In the score~\eqref{eq:score}, every extra span separating two choices multiplies each eigenvalue's contribution by at most $\beta \le 2^{-5000}$. How can every pair of groups contribute $-C_* a_i a_j \sigma_i \sigma_j$, with one constant $C_* > 0$ at every distance, while the signs inside each group are forced to alternate?

Consider three consecutive spans with signs $+, -, +$ and weights $(q_0, q_1, q_2) = (\beta, 1 + \beta^2, \beta)$. How do they act on a span far to the right? Let $\tau$ spans separate it from the third one. For an eigenvalue~$x$, the three choices contribute with factors $x^{\tau+2}$, $x^{\tau+1}$ and $x^\tau$, and together give
\[
 q_0x^{\tau+2} - q_1x^{\tau+1} + q_2x^\tau = x^\tau(\beta - x)(1 - \beta x).
\]
Counting from the left gives the same polynomial by symmetry. It vanishes at $x=\beta$, so this eigenvalue contributes nothing outside the group. Inside it, at $x=\beta$ and up to the factor $c_1^2$, the signs $+,-,+$ score $q_0q_1+q_1q_2-\beta q_0q_2=2\beta+\beta^3$. Flipping the last sign loses $2\beta$. We will multiply such quadratics to cancel the effect of every retained eigenvalue, then perturb the weights to set the two external effects at $\beta$.

Scan the rational estimates $\widehat{\lambda}_1,\dots,\widehat{\lambda}_{L_p}$ from Condition~4(a) in index order and keep the first $k$ indices, stopping just before the first estimate below $2^{-p}$. Index~$1$ is kept because $\beta \ge \beta - \lambda_2$ has a uniform positive lower bound, while index~$L_p$ stops the scan because $\lambda_{L_p} + t^5 \le 2^{-p-2} + t^5 < 2^{-p}$ for large~$p$. Since $t^5 < 2^{-p-1}$, the exact eigenvalues obey
\[
 1 \le k < L_p, \qquad \rho = \lambda_k \ge 2^{-p-1}, \qquad \lambda_{k+1} \le 2^{1-p}.
\]
The estimates may be out of order, so exact and approximate weights use the same $k$ indices. Put $L = 2k + 1 = o(D)$ and place group~$i$ ($1 \le i \le m$) in the $L$ spans from $J + 1 + (i - 1)D$ on.

\begin{lemma}\label{lem:weights}
Assume Conditions~2--4 of Theorem~\ref{thm:criterion} and take $H_0$ in~\eqref{eq:scales} sufficiently large. The exact eigenvalues at the retained indices determine weights in $[2^{-O(p^{b+2})}, 2]$ on the $m$ groups and zero elsewhere, computable to error~$t^3$ in polynomial time. For the score~\eqref{eq:score} with these exact weights, every list with $\max E - E(s) < 2^{-pD/4}$ alternates in every group and its initial signs $\sigma_i = s_{J+1+(i-1)D}$ minimize $|\Delta|$. For all lists alternating within groups,
\begin{equation}\label{eq:quadratic}
 \bigl|E(s) - E_0 + C_* \Delta^2 / 2\bigr| \le 2^{-pD/2},
 \qquad C_* \ge 2^{-pD/16},
\end{equation}
where $E_0$ and $C_*$ are independent of the signs~$s$.
\end{lemma}

\begin{proof}
First we express the loss from breaking alternation as a sum of squares. We then adjust the two ends of each group and bound the cost of rational approximation. Start with a polynomial of degree $d_P=2k=L-1$,
\[
 P(z) = \prod_{\ell=1}^k (\lambda_\ell - z)(1 - \lambda_\ell z)
 = \sum_{r=0}^{d_P} (-1)^r \omega_r z^r,
\]
and give weight $\omega_r$ to position $r = 0, \dots, d_P$ of the group (the three weights above at $k = 1$). The quadratic factors of $P(-z)$ are symmetric with all three coefficients at least~$\rho$, and every degree occurs, so $\omega_r = \omega_{d_P-r} \ge \rho^k$. Also $\sum_r \omega_r = P(-1) \le \exp(2\sum_{\ell=1}^k \lambda_\ell) < 3/2$.

\emph{Sum of squares for alternation.} Fix a spectral value $x = \lambda_\ell$ in~\eqref{eq:score}. Cut an alternating group just before position~$r$ and accumulate its weights on each side with a factor $-x$ per step.
\[
 \mathcal{L}_0 = \mathcal{R}_{d_P+1} = 0, \qquad
 \mathcal{L}_{r+1} = \omega_r - x\mathcal{L}_r, \qquad
 \mathcal{R}_r = \omega_r - x\mathcal{R}_{r+1},
\]
and set $\mathcal{D}_r = \mathcal{R}_r - x\mathcal{L}_r = \sum_{j=0}^{d_P} (-x)^{|r-j|}\omega_j$. Write a group's signs as $s_r = (-1)^r e_r$, so alternation means that all $e_r$ agree. For instance, $(+,-,-)$ becomes $(+,+,-)$. Omitting $c_\ell^2$, positions $r < j$ contribute $-s_rs_j\omega_r\omega_jx^{j-r-1} = e_re_j\omega_r\omega_j(-x)^{j-r-1}$ to the score. For alternating signs, the pairs starting at~$r$ add up to $\omega_r\mathcal{R}_{r+1}$. For the given signs their sum is $\omega_r(\mathcal{R}_{r+1}-u_r)$, where
\[
 u_r = \mathcal{R}_{r+1} - e_r \sum_{j>r} (-x)^{j-r-1} e_j \omega_j
 \qquad (0 \le r \le d_P,\ u_{d_P} = 0).
\]
The group's score loss is thus $\sum_{r=0}^{d_P-1} \omega_r u_r$. We cannot prove alternation by checking these terms one at a time. An individual $u_r$ can be negative. In the three-span example, flipping the last sign gives $u_1 = 2\omega_2$ and $u_0 = -2x\omega_2$, yielding loss $2\beta(1+\beta^2) - 2\beta^3 = 2\beta$ at $x = \beta$.

Where Chen and Xia~\cite[Lemma~3.1]{chenxia} square derivatives of an interpolating polynomial, we square a recurrence. Separating the term $j = r + 1$ in~$u_r$ gives $\mathcal{R}_{r+1} - u_r = e_r e_{r+1}\bigl(\omega_{r+1} - x(\mathcal{R}_{r+2} - u_{r+1})\bigr) = e_r e_{r+1}(\mathcal{R}_{r+1} + x u_{r+1})$. Squaring eliminates $e_r e_{r+1} = \pm 1$ and yields
\[
 2\mathcal{R}_{r+1}(u_r + x u_{r+1}) = u_r^2 - x^2 u_{r+1}^2.
\]
The goal is to collect exactly $2\omega_r u_r$ from two successive equations. To do so, multiply by $\mathcal{L}_{r+1}/\mathcal{R}_{r+1}$ (we show $\mathcal{R}_{r+1} > 0$ below) and sum over $0 \le r < d_P$. Then $2u_r$ has coefficient $\mathcal{L}_{r+1} + x\mathcal{L}_r = \omega_r$ (as $\mathcal{L}_0 = u_{d_P} = 0$). On the right, the coefficient of $u_0^2$ is $\mathcal{L}_1/\mathcal{R}_1 = \omega_0/\mathcal{R}_1$, and for $0 < r < d_P$ that of $u_r^2$ is $\mathcal{L}_{r+1}/\mathcal{R}_{r+1} - x^2\mathcal{L}_r/\mathcal{R}_r$. Putting this difference over the common denominator $\mathcal{R}_r\mathcal{R}_{r+1}$ gives numerator
\[
 (\omega_r-x\mathcal{L}_r)(\omega_r-x\mathcal{R}_{r+1})-x^2\mathcal{L}_r\mathcal{R}_{r+1}
 =\omega_r(\mathcal{R}_r-x\mathcal{L}_r)=\omega_r\mathcal{D}_r .
\]
We have proved
\begin{equation}\label{eq:squares}
 2\sum_{r=0}^{d_P-1} \omega_r u_r
 = \frac{\omega_0}{\mathcal{R}_1} u_0^2
 + \sum_{r=1}^{d_P-1} \frac{\omega_r \mathcal{D}_r}{\mathcal{R}_r \mathcal{R}_{r+1}} u_r^2.
\end{equation}

\emph{Positivity of the coefficients.} For a retained eigenvalue $x \in \{\lambda_1,\dots,\lambda_k\}$, let $q_j$ be the nonnegative coefficients of $P(-z)/\bigl((x+z)(1+xz)\bigr)$ (zero outside $0 \le j \le d_P - 2$), so that $\omega_r = xq_r + (1 + x^2)q_{r-1} + xq_{r-2}$. The recurrences then give $\mathcal{L}_r = q_{r-2} + x q_{r-1}$, $\mathcal{R}_r = q_{r-1} + x q_{r-2}$, and $\mathcal{D}_r = (1 - x^2)q_{r-1}$, so $\mathcal{R}_r \ge \rho^k$ ($1 \le r \le d_P$) and $\mathcal{D}_r \ge \rho^k/2$ ($0 < r < d_P$).

For any remaining spectral value $0 \le x \le \rho$, let $\mathcal{D}_r = \sum_j (-x)^{|r-j|}\omega_j$ for every integer~$r$. Symmetry gives $\mathcal{D}_0 = \mathcal{D}_{d_P} = P(x) \ge 0$, and $\mathcal{D}_{-1} = -x\mathcal{D}_0$. Build $P(-z)$ from its quadratic factors $(b' + z)(1 + b'z) = b' + (1 + (b')^2)z + b'z^2$, with $b' \ge x$. A single factor has $\mathcal{D}_1 = 1 + (b')^2 - 2b'x > 0$. Each new factor replaces $\omega_r$ by $b'\omega_r + (1 + (b')^2)\omega_{r-1} + b'\omega_{r-2}$, and hence $\mathcal{D}_r$ by $b'\mathcal{D}_r + (1 + (b')^2)\mathcal{D}_{r-1} + b'\mathcal{D}_{r-2}$. The new values stay positive for $0 < r < d'$, where $d'$ is the degree reached so far. At $r = 1$ the new value is $b'\mathcal{D}_1 + (1 + (b')^2 - b'x)\mathcal{D}_0 > 0$, symmetry handles $r = d' - 1$, and at every other~$r$ all three terms are nonnegative and the middle one is positive.

To recover the signs of the denominators in~\eqref{eq:squares}, subtract the recurrences at position $r-1$. We get $\mathcal{R}_{r-1}-\mathcal{L}_r=x(\mathcal{L}_{r-1}-\mathcal{R}_r)$. Thus $\mathcal{D}_r+x\mathcal{D}_{r-1}=(1-x^2)\mathcal{R}_r$. Since $x<1$, this gives $\mathcal{R}_r>0$ for $1\le r<d_P$, and $\mathcal{R}_{d_P}=\omega_{d_P}>0$.

By~\eqref{eq:squares}, every spectral value thus contributes a nonnegative loss. To find one strictly positive square, look at the last break in alternation. If such a break exists, let $r$ be the largest index with $e_r \ne e_{r+1}$. All later $e_j$ agree, so $u_{r+1}=0$. Since $e_re_{r+1}=-1$, the unsquared recurrence gives $u_r=2\mathcal{R}_{r+1}$. At $x = \beta$, if $r > 0$ then $\mathcal{R}_r \le \omega_r$ yields $(\omega_r \mathcal{D}_r / (\mathcal{R}_r\mathcal{R}_{r+1})) u_r^2 / 2 = 2(\omega_r/\mathcal{R}_r)\mathcal{D}_r\mathcal{R}_{r+1} \ge \rho^{2k}$, while at $r = 0$ we get $(\omega_0/\mathcal{R}_1) u_0^2 / 2 = 2\omega_0\mathcal{R}_1 \ge \rho^{2k}$. Multiplying by $c_1^2$ gives loss at least $c_1^2 \rho^{2k}$.

\emph{Cancelling distance from both ends.} We want to retain all zeros except the one at $\beta$ and its reciprocal. Write $R(z) = P(z)/\bigl((\beta - z)(1 - \beta z)\bigr)$, and for group~$i$ ($1 \le i \le m$) set $P_i(z) = P(z) + R(z)(h_i + h'_i z^2)$, with reversed polynomial $P_i^*(z) = z^{d_P}P_i(1/z)$. Between position~$r$ of group~$i$ and position~$s$ of group~$j$ ($i < j$) lie $(d_P - r) + D(j - i) - L + s$ intervening spans (Fig.~\ref{fig:groups}). As in the three-span example, $P_i^*(x)$ is the factor with which group~$i$ acts on spans to its right, and $P_j(x)$ the factor with which group~$j$ acts on spans to its left. For alternating lists with initial signs $\sigma_i, \sigma_j$, the pairs between the two groups thus multiply $-c_\ell^2$ at $x = \lambda_\ell$ in~\eqref{eq:score} by $\sigma_i\sigma_j P_i^*(x)\, x^{D(j-i)-L}\, P_j(x)$. Choose $h_i, h'_i$ to solve
\begin{equation}\label{eq:calibrate}
 P_i(\beta) = a_i \beta^{D(m+1-i)}, \qquad P_i^*(\beta) = a_i \beta^{Di}.
\end{equation}
At $x = \beta$ the product then equals $\sigma_i\sigma_ja_ia_j\beta^{D(m+1)-L}$ for every pair, since $Di + D(j-i) - L + D(m+1-j) = D(m+1) - L$. The positions of the groups have cancelled.

Because $P(\beta) = P^*(\beta) = 0$ and $R$ is its own reversal, this system has matrix $R(\beta)\bigl(\begin{smallmatrix}1&\beta^2\\ \beta^2&1\end{smallmatrix}\bigr)$ and determinant $R(\beta)^2(1 - \beta^4)$ with $|R(\beta)| \ge ((\beta - \lambda_2)/2)^{k-1}$ by Condition~2. As $A \le 2^p$ and $k = O(p^{b+1})$, $|h_i|, |h'_i|$ and the sum of absolute coefficient changes in $P_i$ are $2^{-\Omega(D)}$, so the coefficients of $P_i$ still alternate in sign and their absolute values, the span weights, lie in $[2^{-O(p^{b+2})}, 2]$. 

It remains to check that tuning the two ends cannot undo alternation. All changes to internal scores and all between-group interactions sum to $2^{-\Omega(D)}$ (the latter cross at least $D - L$ spans, with $\beta \le 2^{-5000}$ and $\sum_\ell c_\ell^2 = \Op(1)$), negligible next to $c_1^2\rho^{2k} \ge 2^{-O(p^{b+2})}$. If some groups of~$s$ fail to alternate, making them alternate raises the score by at least $c_1^2\rho^{2k} - 2^{-\Omega(D)} > 2^{-pD/4}$, so $\max E - E(s) < 2^{-pD/4}$ forces alternation.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round,>=Latex,every node/.style={text=black}]
\tikzset{
  cell/.style={draw=navy,thick,fill=tint,minimum width=0.52cm,minimum height=0.48cm,inner sep=0pt,font=\small\bfseries,text=black},
  hi/.style={draw=ember,very thick,fill=warm,double,double distance=0.8pt,minimum width=0.52cm,minimum height=0.48cm,inner sep=0pt,font=\small\bfseries,text=black}
}
\foreach \r/\sgn in {0/+,1/-,2/+,3/-,4/+,5/-,6/+} {
  \ifnum\r=1
    \node[hi] (L\r) at (0.52*\r,0) {$\sgn$};
  \else
    \node[cell] (L\r) at (0.52*\r,0) {$\sgn$};
  \fi
}
\foreach \s/\sgn in {0/+,1/-,2/+,3/-,4/+,5/-,6/+} {
  \ifnum\s=4
    \node[hi] (R\s) at (8.40+0.52*\s,0) {$\sgn$};
  \else
    \node[cell] (R\s) at (8.40+0.52*\s,0) {$\sgn$};
  \fi
}
\draw[black!70,dashed,semithick] (3.40,0)--(8.12,0);
\node[font=\footnotesize,fill=white,inner sep=3pt] at (5.80,0) {gap between groups};

\node[font=\footnotesize\bfseries] at (1.56,1.42) {group $i$};
\node[font=\footnotesize\bfseries] at (9.96,1.42) {group $j$};
\node[font=\footnotesize] at (5.80,0.92) {count from the gap};

\draw[->,pine,very thick] (3.12,0.52)--(0.00,0.52);
\node[font=\footnotesize] at (3.12,0.92) {$0$};
\node[font=\footnotesize] at (0.52,0.92) {$6-r$};

\draw[->,pine,very thick] (8.40,0.52)--(11.52,0.52);
\node[font=\footnotesize] at (8.40,0.92) {$0$};
\node[font=\footnotesize] at (10.48,0.92) {$s$};

\node[font=\footnotesize] at (-0.08,-0.48) {$0$};
\node[font=\footnotesize\bfseries] at (0.60,-0.48) {$r{=}1$};
\node[font=\footnotesize] at (3.16,-0.48) {$6$};
\node[font=\footnotesize] at (5.80,-0.48) {position from the left};
\node[font=\footnotesize] at (8.40,-0.48) {$0$};
\node[font=\footnotesize\bfseries] at (10.48,-0.48) {$s{=}4$};
\node[font=\footnotesize] at (11.52,-0.48) {$6$};

\draw[black,semithick] (0.78,-0.92)--(3.38,-0.92);
\draw[navy,very thick] (3.38,-0.92)--(5.56,-0.92) (6.04,-0.92)--(8.14,-0.92);
\draw[navy,thick] (5.64,-1.04)--(5.76,-0.80) (5.84,-1.04)--(5.96,-0.80);
\draw[black,semithick] (8.14,-0.92)--(10.22,-0.92);
\foreach \x in {0.78,3.38,8.14,10.22} {
  \draw[black,semithick] (\x,-0.80)--(\x,-1.04);
}
\node[font=\footnotesize] at (2.08,-1.28) {$5\ \text{in }i$};
\node[font=\footnotesize] at (5.80,-1.28) {$D(j-i)-L$};
\node[font=\footnotesize] at (9.18,-1.28) {$4\ \text{in }j$};

\node[font=\footnotesize,anchor=east] at (0.28,-1.84) {$49$ pairs};
\node[font=\footnotesize] at (1.56,-1.84) {$P_i^*(\beta)$};
\node[font=\footnotesize] at (3.72,-1.84) {$\cdot$};
\node[font=\footnotesize] at (5.80,-1.84) {$\beta^{D(j-i)-L}$};
\node[font=\footnotesize] at (7.88,-1.84) {$\cdot$};
\node[font=\footnotesize] at (9.96,-1.84) {$P_j(\beta)$};

\node[font=\footnotesize,anchor=east] at (0.28,-2.40) {\eqref{eq:calibrate}};
\node[font=\footnotesize] at (1.56,-2.40) {$a_i \beta^{Di}$};
\node[font=\footnotesize] at (3.72,-2.40) {$\cdot$};
\node[font=\footnotesize] at (5.80,-2.40) {$\beta^{D(j-i)-L}$};
\node[font=\footnotesize] at (7.88,-2.40) {$\cdot$};
\node[font=\footnotesize] at (9.96,-2.40) {$a_j \beta^{D(m+1-j)}$};
\end{tikzpicture}
\caption{Why does distance disappear in Lemma~\ref{lem:weights}? Signs alternate within each group of $L=7$ spans. Count from zero on the left. Between the framed positions $r=1$ and $s=4$ lie five spans in~$i$, the gap (schematic), and four spans in~$j$. The distance factor is $\beta^5\cdot\beta^{D(j-i)-L}\cdot\beta^4$. Each of the seven choices in $i$ pairs with all seven in $j$. The first product sums these $49$ signed, weighted terms after factoring out $\sigma_i\sigma_j$. After~\eqref{eq:calibrate}, the exponents sum to $D(m+1)-L$, independent of $i$ and $j$.}
\label{fig:groups}
\end{figure}

Restrict now to alternating lists. Flipping all signs of a group keeps its internal score. For $2\le\ell\le k$, $P_i^*(\lambda_\ell)=P_j(\lambda_\ell)=0$ because $R(\lambda_\ell)=0$ and $R$ has symmetric coefficients. At $\beta$, each pair $i < j$ contributes $-C_* a_i a_j \sigma_i \sigma_j$ with $C_* = c_1^2 \beta^{D(m+1)-L}$. Since $\beta \ge \beta - \lambda_2$ and $|c_1|$ have uniform positive lower bounds and $m + 1 \le p/H_0$, taking $H_0$ large yields $C_* \ge 2^{-pD/16}$. Discarded eigenvalues ($\ell > k$) satisfy $\lambda_\ell \le 2^{1-p}$ and contribute at most $\poly(p)\,2^{-(p-1)(D-L)} \le 2^{-pD/2}$ across all group pairs. 

Substituting $2\sum_{i<j} a_i a_j \sigma_i \sigma_j = \Delta^2 - \sum_i a_i^2$ and absorbing internal scores and constants into $E_0$ proves~\eqref{eq:quadratic}. Distinct values of $\Delta^2$ differ by at least~$1$, so a list with nonminimal $|\Delta|$ falls below the maximum by at least $C_*/2 - 2\cdot2^{-pD/2} > 2^{-pD/4}$.

\emph{Rational computation and bit stability.} Use the estimates $\widehat{\lambda}_1,\dots,\widehat{\lambda}_k$ in index order, clipped to $[0,1]$. Measure a polynomial by the sum of absolute coefficients. Each quadratic factor has size at most $4$ and changes by $O(t^5)$. Telescoping gives $O(k4^kt^5)$ for the product. A power $x^j$ on $[0,1]$ amplifies errors by at most $j$, by the mean value theorem. With the bounds on $|R(\beta)|$ and $1-\beta^4>1/2$ for the two divisions, total amplification is at most $2^{O(k+p)}\poly(D,m)$, giving error below $t^3$. Degrees, exponents and factor counts are polynomial, so common denominators keep bit costs polynomial.
\end{proof}

\subsection{Reading an answer and calibrating the threshold}\label{sec:calibration}

Given a \Part{} instance, compute $\widehat w_r$ by Lemma~\ref{lem:weights}, $v_r=t\widehat w_r$ and $d_r$ by Section~\ref{sec:expansion}, both shifts zero off the groups. Place the rational centres as in Section~\ref{sec:linear-gp}. For search, query the oracle once. In either convention read $s_i=+1$ exactly when $B_i^+$ occurs. By~\eqref{eq:margin}, any mode loses at most $2t^{1/4}<2^{-pD/4}$ in score. Hence the signs at spans $J+1+(i-1)D$ minimize $|\Delta|$ regardless of ties.

By~\eqref{eq:margin}--\eqref{eq:quadratic}, each alternating list has probability within $E_*$ of $U_* - V_* \Delta^2$, with numbers
\[
 U_* = P_0(C + t^2 E_0), \qquad V_* = \frac{1}{2} P_0 t^2 C_*, \qquad
 E_* = P_0\bigl(t^2 2^{-pD/2} + t^{9/4}\bigr).
\]
For decision we must separate $\min\Delta^2=0$ from $\min\Delta^2\ge1$ without an oracle or exact values of $U_*,V_*$. Two test lists suffice to fit a line in $\Delta^2$. Alternate within every group, first taking all initial signs positive ($\Delta=A$), then reversing every sign in group~$1$ ($\Delta=A-2a_1$). For $(3,5,6,8)$ the two discrepancies are $22$ and $16$.

For each test list evaluate $P_0$ times the constant and quadratic terms of~\eqref{eq:polynomial} using Condition~4(b)--(c). By Section~\ref{sec:expansion}, this estimates $P_0(C+t^2 E(s))$ to error $t^4$. By~\eqref{eq:quadratic} the two values $y_+,y_-$ therefore estimate $U_*-V_*A^2$ and $U_*-V_*(A-2a_1)^2$ within $t^4+E_*\le2E_*$. Fit the line $\widehat U-\widehat V\Delta^2$ and set
\[
 \widehat{V} = \frac{y_- - y_+}{4a_1(A - a_1)}, \qquad
 \widehat{U} = y_+ + A^2 \widehat{V}, \qquad
 \zeta = \widehat{U} - \frac{\widehat{V}}{4}, \qquad \eta = t^3.
\]

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round,>=Latex,every node/.style={text=black}]
\begin{scope}[shift={(0,0)}]
  \draw[->,black,semithick] (0,0)--(4.85,0) node[right,font=\footnotesize] {$\Delta^2$};
  \draw[black,semithick] (0,0)--(0,0.19);
  \draw[black,semithick] (-0.11,0.12)--(0.11,0.26) (-0.11,0.24)--(0.11,0.38);
  \draw[->,black,semithick] (0,0.31)--(0,2.80) node[right=2pt,font=\footnotesize] {$U_* - V_* \cdot \Delta^2$};
  \coordinate (Y0) at (0,2.34);
  \coordinate (P1) at (2.2016,1.3544);
  \coordinate (P2) at (4.1624,0.4766);
  \draw[pine,very thick] (Y0)--(4.52,0.316);
  \draw[black!60,densely dotted,semithick] (P1)--(2.2016,0) (P2)--(4.1624,0);
  \draw[black!60,densely dotted,semithick] (P1)--(0.35,1.3544) (P2)--(0.35,0.4766);
  \draw[<-,ember,thick] (0.72,1.3544)--(0.72,0.4766)
    node[midway,right=3pt,font=\footnotesize\bfseries,text=black] {$228V_*$};
  \fill[pine,draw=black,thin] (P1) circle (2.4pt) (P2) circle (2.4pt);
  \node[font=\footnotesize,above=1pt,align=center] at (2.72,1.66) {$\Delta=16$\\$(-,+,+,+)$};
  \node[font=\footnotesize,above=3pt,align=center] at (4.30,0.80) {$\Delta=22$\\$(+,+,+,+)$};
  \node[font=\footnotesize,left=2pt] at (Y0) {$U_*$};
  \node[font=\footnotesize,below=2pt] at (0,0) {$0$};
  \node[font=\footnotesize,below=2pt] at (2.2016,0) {$256$};
  \node[font=\footnotesize,below=2pt] at (4.1624,0) {$484$};
  \node[font=\small] at (2.35,-0.94) {(a) Flipping group 1 raises the value};
\end{scope}

\begin{scope}[shift={(6.15,0.68)}]
  \pgfmathsetmacro{\Xzero}{0.38}
  \pgfmathsetmacro{\Xscale}{4.60}
  \pgfmathsetmacro{\Xym}{\Xzero + \Xscale*(-1/16)}
  \pgfmathsetmacro{\Xyp}{\Xzero + \Xscale*(1/16)}
  \pgfmathsetmacro{\Xbl}{\Xzero + \Xscale*(1/8)}
  \pgfmathsetmacro{\Xmid}{\Xzero + \Xscale*(1/4)}
  \pgfmathsetmacro{\Xbr}{\Xzero + \Xscale*(3/8)}
  \pgfmathsetmacro{\Xno}{\Xzero + \Xscale*(15/16)}
  \pgfmathsetmacro{\Xone}{\Xzero + \Xscale*(1)}

  \fill[warm] (\Xbl,-0.18) rectangle (\Xbr,1.26);
  \draw[ember!80,thin] (\Xbl,-0.18)--(\Xbl,1.26) (\Xbr,-0.18)--(\Xbr,1.26);
  \draw[ember,dashed,thick] (\Xmid,-0.18)--(\Xmid,1.26);

  \draw[->,black,semithick] (-0.28,0)--(5.62,0) node[right,font=\footnotesize] {$x$};
  \draw[black,thick] (\Xzero,-0.11)--(\Xzero,0.11) node[below=4pt,font=\footnotesize] {$0$};
  \draw[black,thick] (\Xmid,-0.11)--(\Xmid,0.11) node[below=5.5pt,font=\footnotesize] {$1/4$};
  \draw[black,thick] (\Xone,-0.11)--(\Xone,0.11) node[below=4pt,font=\footnotesize] {$1$};

  \draw[pine,very thick] (\Xym,0.84)--(\Xyp,0.84);
  \draw[pine,fill=white,thick] (\Xym,0.84) circle (2.0pt) (\Xyp,0.84) circle (2.0pt);
  \node[font=\footnotesize\bfseries,above=2pt] at (\Xzero,0.88) {yes};
  \node[font=\scriptsize,below=4pt] at ({\Xzero-0.20},0.80) {$|x|<1/16$};

  \draw[->,pine,very thick] (\Xno,0.84)--(5.58,0.84);
  \draw[pine,fill=white,thick] (\Xno,0.84) circle (2.0pt);
  \node[font=\footnotesize\bfseries,above=2pt] at (5.12,0.88) {no};
  \node[font=\scriptsize,below=4pt] at (5.08,0.80) {$x>15/16$};

  \node[font=\footnotesize\bfseries,above=2pt] at (\Xmid,1.28) {$p_* = \zeta$};
  \node[font=\footnotesize] at (2.82,2.38) {$x = x(p_*) = \tfrac{1}{4}+(\zeta-p_*)/V_*$};
  \draw[<-,navy,semithick] (2.48,1.58)--(4.02,1.58);
  \node[font=\scriptsize,above=2pt] at (3.25,1.58) {larger $p_*$};

  \draw[ember,thick] (\Xbl,-0.66)--(\Xbr,-0.66);
  \draw[ember,thick] (\Xbl,-0.56)--(\Xbl,-0.76) (\Xbr,-0.56)--(\Xbr,-0.76);
  \node[font=\scriptsize,below=2pt] at (\Xbl,-0.76) {$1/8$};
  \node[font=\scriptsize,below=2pt] at (\Xbr,-0.76) {$3/8$};
  \node[font=\footnotesize,right=5pt] at (\Xbr,-0.66) {width $1/4>2\eta/V_*$};

  \node[font=\small] at (2.68,-1.62) {(b) Both cases lie outside the band};
\end{scope}
\end{tikzpicture}
\caption{In~(a), two test lists calibrate the line for $(3,5,6,8)$. The tuples give the initial group signs. Flipping group~$1$ changes the signed sum from $22$ to $\Delta=-3+5+6+8=16$. The point moves left along the ideal line and its ordinate rises by $(22^2-16^2)V_*=228V_*$ (broken vertical axis). In~(b), $x$ is approximately the minimum of $\Delta^2$, so larger values of $p_*$ lie farther left. A perfect partition (here $3+8=5+6$) gives $|x|<1/16$ (left of the shaded band $[1/8,3/8]$). Instances with no perfect partition give $x>15/16$ (right of it). The band, centred at $p_*=\zeta$, strictly contains the rescaled gap $2\eta/V_*$.}
\label{fig:calibration}
\end{figure}
On the fitted line, $\zeta$ lies one quarter of the way from the value at $\Delta^2=0$ to that at $\Delta^2=1$. The difference $y_--y_+$ removes the common intercept (Fig.~\ref{fig:calibration}(a)).

The denominator $A^2-(A-2a_1)^2=4a_1(A-a_1)$ is at least $4$. Thus $|\widehat{V} - V_*| \le E_*$, $|\widehat{U} - U_*| \le (2 + A^2)E_*$, and $\bigl|\zeta-(U_*-V_*/4)\bigr|\le\mbox{$(3+A^2)E_*$}$. Since $A \le 2^p$, $pD = o(Q)$, $P_0 \ge t^{1/20}$, and $C_* \ge 2^{-pD/16}$, we have $(5 + A^2)E_* < V_*/16$ and $\eta < V_*/8$, so $|\zeta - (U_* - V_*/4)| + E_* < V_*/16$. 

To read Fig.~\ref{fig:calibration}(b) in units of one step in $\Delta^2$, put $x(p_*) = \frac{1}{4} + (\zeta - p_*)/V_*$. Every mode alternates within each group and its initial signs minimize $|\Delta|$. Hence $x(p_*)$ differs from $\min\Delta^2$ by less than $1/16$. In a yes-instance, $|x(p_*)|<1/16$ gives $p_*>\zeta+\eta$. In a no-instance, $x(p_*)>15/16$ gives $p_*<\zeta-\eta$.

Because $C = 1 + \Op(t)$ and all scores are polynomially bounded, $\zeta/P_0 = 1 + o(1)$, giving $0 < \zeta < 1$ since $P_0 \le 2^{-N}$. The same inputs satisfy the relative promise of Theorem~\ref{thm:decision}. Indeed $p_* > \zeta$ in yes-instances, and $p_* < \zeta-\eta \le \zeta-\eta\zeta=(1-\eta)\zeta$ in no-instances. Finally, $\eta = 2^{-3Q}$ satisfies $k_0 = 3Q \le 1500n$ because $n \ge N \ge 2J \ge Q/500$. This completes the proof of Theorem~\ref{thm:criterion}.

\section{Gaussian points and points in a disk}\label{sec:applications}

With two candidates and two blockers per span we verify Conditions~1--3, deferring $\lambda_{L_p}\le2^{-p-2}$ to Section~\ref{sec:computation}. Gaussian blockers rarely reach the hull. Disk blockers often do, so Section~\ref{sec:exclusion} treats the laws separately.

Set $b=2$ in~\eqref{eq:scales}. We choose a small dyadic $0<r<1/16$ below. Use $M=1024h/r$ for Lemma~\ref{lem:geom} and $W=t^{-20}$ to limit horizontal motion. For Gaussians take $h=Q^2$ for confinement and $c=32$ for rare blocking. On the disk take $(h,c)=(16,0)$. In~\eqref{eq:light} use $u_i=v_i$. The physical separation $u_i^{\mathrm{phys}}$ equals $v_i$ if positive and $t^9$ otherwise. At $v_i = 0$, the candidates keep their physical ordinates $\ell_i(i - 1/2) + h \pm d_i$ at the local abscissas $(1 \mp t^9)/2$, so their nominal residual heights change by at most $MNt^9$, absorbed into $E_h$ below. Take centre tolerance $\epsilon_0 = t^6$ and confine all $5N + 1$ displacements to radius $R = h/4$. On the disk, confinement holds with probability~$1$. For Gaussians, polar integration gives $\Prob(\norm{Z_i} > R) = e^{-R^2/2}$, so confinement fails with probability at most $(5N + 1)e^{-h^2/32} = o(t^5)$.

\paragraph{Confinement and canonical approximation (Condition~1(ii)).}
Confinement keeps normalized motion below $(h/4+t^6)/W=o(t^9)$, preserving order. Even including the $t^9/2$ offset from the midpoint at $v_i=0$, the bound $\epsilon=t^9$ gives $E_h=\epsilon_0+2MN\epsilon=O(t^6)$. Residual heights have modulus at most $R+E_h+\max(0,h+t,|rh-c|)\le2h$ since $0\le c\le h$. This covers both lines at interior anchors. Take $s_0=r/2$ and $s_{\min}=r/4$ in Lemma~\ref{lem:geom}. Then $4h/s_{\min}=16h/r<M$ and $M(N-1)(s_0-2\epsilon)\ge256h$. Also $0 < u_i^{\mathrm{phys}} \le 3t < 1/3$, and both candidates clear chord $A_{i-1}A_i$, so canonical probabilities need no chord test. 

In the ideal tests at $v=0$, $B_i^+$ beats $B_i^-$ when its height $h + d + z$ exceeds the rival's height $h - d + y_{\mathrm{riv}}$, as in~\eqref{eq:light}, and the separation $t^9$ costs $O(ht^9)$ in interpolation plus $O(MNt^9)$ in residual heights, together $o(t^6)$. Section~\ref{sec:chain}'s strip bound gives Condition~1(ii) with error $o(t^5)$, uniform in the signs.

For an interpolation fraction $s$, define $L_s(x, z) = c + (1 - s)x + sz + (s - r)h$. Without the chord test, and with $u = v$ and $a_\pm = r/(1\mp v)$ in~\eqref{eq:thresholds}, the kernel of Section~\ref{sec:chain} becomes
\begin{equation}\label{eq:light}
 K^+_{v,d}(x, y)
 = \int F\!\left(z + 2d + \frac{2v(y - h - d - z)}{1 + v}\right)
 F\bigl(L_{a_+}(x, z + d)\bigr)\, F\bigl(L_{a_-}(y, z + d)\bigr)\dd F(z),
\end{equation}
and $K^-_{v,d} = (K^+_{v,-d})^*$. At zero controls, set $B_r(x, z) = F(c + (1-r)x + rz)$ and $\mathrm{d}\omega(z) = F(z)\dd F(z)$, so $\omega(\R) = 1/2$. Then $K(x, y) = \int B_r(x, z)B_r(y, z)\dd\omega(z)$, free of $h$ and~$p$.

This is a \emph{Gram representation} $K=B_rB_r^*$, like $BB^\top$ for a matrix. In particular $\ip{f}{Kf}=\norm{B_r^*f}^2\ge0$. The operator $B_r$ maps $L^2(\mathrm{d}\omega)$ to $L^2(\mathrm{d}F)$. Its \emph{Hilbert--Schmidt norm} is the continuous analogue of the Frobenius norm,
\[
 \norm{B_r}_{\HS}^2=\iint B_r(x,z)^2\dd F(x)\dd\omega(z).
\]
We use two facts about a square-integrable kernel $J$. First, $J$ is compact and $\norm{J}\le\norm{J}_{\HS}$~\cite[Section~6.3]{teschl}, so a bound on the integral controls the operator. Second, $JJ^*$ and $J^*J$ have the same positive eigenvalues with multiplicities, and these eigenvalues sum to $\norm{J}_{\HS}^2$~\cite[Theorem~6.7 and Lemma~6.10]{teschl}. The source treats one space. Here $\psi\mapsto\sqrt F\,\psi$ identifies $L^2(\mathrm{d}\omega)$ with $L^2(\mathrm{d}F)$. Thus $K$ is compact with eigenvalue sum $\tr K=\norm{B_r}_{\HS}^2\le\omega(\R)=1/2$.

\subsection{The first two spectral directions}\label{sec:light-spectrum}

At $r=0$ each blocker compares only with its anchor, giving rank one. How can moving the blockers slightly inward separate $\beta$ from $\lambda_2$ while keeping $\sum_{\ell\ge1}\lambda_\ell$ small?

For the Gaussian, $g$ is the standard normal density. On the beta disk, rescaling horizontal slices gives $g(x)=b_a(1-x^2)_+^{a+1/2}$, where $b_a^{-1}=\int_{-1}^1(1-x^2)^{a+1/2}\dd x$. Since $a\ge0$, the exponent is at least $1/2$. Both densities are bounded and $1/2$-H\"older, even at the disk endpoints.
 
Here is the form of the \emph{min--max principle} we need (apply~\cite[Theorem~4.12]{teschl} to $-K$). Let $K$ be compact and self-adjoint with $\ip{f}{Kf}\ge0$ for every $f$. List its eigenvalues $\theta_0\ge\theta_1\ge\cdots$, appending zeros if necessary. The Rayleigh quotient of a unit vector $f$ is $\ip{f}{Kf}$. For any $\psi_1,\ldots,\psi_j$,
\[
 \theta_j \le \sup\bigl\{\ip{f}{Kf} : \norm{f} = 1,\ f \perp \psi_1,\dots,\psi_j\bigr\},
\]
Indeed, the first $j+1$ eigenfunctions span a space containing such a unit vector, with quotient at least $\theta_j$. Equality holds when $\psi_1,\ldots,\psi_j$ are the first $j$ eigenfunctions. Thus to bound $\theta_1$ above we can remove \emph{any one} direction. Replacing $K$ by another such operator $K'$ changes each quotient, hence each eigenvalue, by at most $\norm{K-K'}$.

Put $\phi(x) = F(c + x)$, so $B_0(x,z) = \phi(x)$. As $g$ is bounded and second moments are finite, $\norm{B_r - B_0}_{\HS} = O(r)$. If $\int f\dd\omega = 0$, then $B_0f = 0$, so $\norm{B_rf} = O(r)\norm{f}$. Apply the principle to $B_r^*B_r$ (same positive eigenvalues as~$K$) with $j = 1$ and $\psi_1 = \one$. Thus $\theta_1 = O(r^2)$, $\nu = \norm{B_r}^2 \to \norm{B_0}^2 = \norm{\phi}^2/2$, $\beta = \theta_1/\nu = O(r^2)$, and $\sum_{\ell \ge 1}\lambda_\ell = \norm{B_r}_{\HS}^2/\nu - 1 \to 0$.

Choose $f_0 \ge 0$ (as $K(x,y) \ge 0$, $\ip{|f|}{K|f|} \ge \ip{f}{Kf}$). Projecting $\nu f_0 = B_r B_r^* f_0$ onto $\phi^\perp$ removes~$B_0$ and leaves $O(r)$, so $f_0 \to \phi/\norm{\phi}$. On the disk $F(X)$ is uniform, so $\norm{\phi}^2 = 1/3$ and $\ip{\one}{\phi} = 1/2$. For Gaussians ($c = 32$), $\ip{\one}{\phi} = \Prob(Y - X \le 32) > 0.99$, so $0.98 < \ip{\one}{\phi}^2 \le \norm{\phi}^2 \le 1$. Small~$r$ gives $\nu > 1/8$ and the first three displayed bounds of Condition~2.

Fix such an $r > 0$. On the interior of either support, $(\log g)'$ strictly decreases and $g$ vanishes at the left end. Integrating $g'(y) > g(y)g'(x)/g(x)$ over $y < x$ gives $g(x) > F(x)g'(x)/g(x)$, so $(\log F)' = g/F$ strictly decreases too. Hence $\log B_r$ has mixed derivative $(1-r)r(\log F)'' < 0$ on the interior of the product support, and integrating over $[x,y]\times[z,w]$ gives strictly negative $2\times 2$ minors $\mathcal{D}(x, y; z, w) = B_r(x, z)B_r(y, w) - B_r(x, w)B_r(y, z) < 0$ ($x < y$, $z < w$). 
 
\paragraph{Why look at ordered pairs?}
To separate $\theta_1$ from $\theta_2$, consider an operator with eigenvalues $\theta_i\theta_j$ for $i<j$. Its first two are $\theta_0\theta_1$ and $\theta_0\theta_2$, so it suffices to show that its largest eigenvalue is simple. Restrict $\mathrm{d}F(x)\dd F(y)$ to $x<y$ without renormalizing and define
\begin{equation}\label{eq:exterior}
 \mathcal{E}(x, y; x', y')
 = \begin{vmatrix} K(x, x') & K(x, y') \\ K(y, x') & K(y, y') \end{vmatrix}
 = \int_{z < w} \mathcal{D}(x, y; z, w)\,\mathcal{D}(x', y'; z, w)\dd\omega(z)\dd\omega(w),
\end{equation}
where the second equality is Andr\'eief's identity~\cite[(1.7)]{forrester}. To check it, expand the product of the two minors. Its integral over all pairs $(z, w)$ is twice the determinant, and the integrand is symmetric in $z, w$. Since $\mathcal{D} < 0$, we have $\mathcal{E} > 0$ on the interior of $\{x < y\}^2$.

To see the products, extend a function $u$ on ordered pairs to the whole square by $u(y,x)=-u(x,y)$ for $x<y$ and put zero on the diagonal. Apply $K$ separately in each variable. Split the integral into $x'<y'$ and $x'>y'$ and swap $x',y'$ in the second half. The minus sign gives exactly the determinant in~\eqref{eq:exterior}, with no factor of two.

Take an orthonormal eigenbasis of $K$, including a basis of $\ker K$. The products $f_i(x)f_j(y)$ form an orthonormal basis on the square~\cite[Lemma~1.10]{teschl}. In the extension of $u$, the coefficients satisfy $a_{ij}=-a_{ji}$, so $a_{ii}=0$. The differences
\[
 f_i(x)f_j(y)-f_j(x)f_i(y),\qquad i<j,
\]
therefore form a complete system after restriction. They are orthonormal there since each inner product on the square splits equally between the two halves. Applying $K$ in both variables multiplies each difference by $\theta_i\theta_j$.

The constant function gives a positive quotient, so $\theta_0\theta_1>0$. If a unit maximizer changed sign on sets of positive measure, taking its absolute value would strictly increase the quotient because $\mathcal E>0$ almost everywhere. For a nonnegative maximizer $f$, the eigenvalue equation $\theta_0\theta_1 f(X)=\int_{x'<y'}\mathcal E(X,Y)f(Y)\dd F(x')\dd F(y')$ with $X=(x,y)$ and $Y=(x',y')$ gives $f>0$ almost everywhere. Thus two maximizers cannot be orthogonal, and $\theta_0\theta_1$ is simple. It follows that $\theta_1>\theta_2$. Since $K$ is independent of $p$, so is the positive gap $\beta-\lambda_2$. Choose the sign of $f_1$ so that the top eigenfunction $\chi(x,y)=f_0(x)f_1(y)-f_1(x)f_0(y)$ is positive for almost all $x<y$.

\subsection{The effect of moving the candidates}\label{sec:light-sensitivity}

To verify Condition~3, we bound the derivatives of~\eqref{eq:light} in Hilbert--Schmidt norm and prove uniform positive lower bounds on $\ip{f_0}{Hf_0}$ and $|\ip{f_1}{Vf_0}|$. Formula~\eqref{eq:light} makes sense for $|v| \le 1/2$ and all~$d$, so its derivatives on $[-3t,3t]^2$ are two-sided. Let $m = 1 + h + |x| + |y| + |z|$, and compare $(v,d)$ with $(v',d')$ at sum distance $\delta \le 1$, where $|d|, |d'| \le 1$. The three arguments of $F$ have first and second derivatives $O(m)$. Because $g$ is bounded and $1/2$-H\"older, the first derivatives of the integrand at the two points differ by $O(m^{3/2}\delta^{1/2})$. Cauchy--Schwarz in $z$ bounds the square of the integral by the integral of the square. Integrating also in $x,y$ now uses only third moments of $\mathrm{d}F$, so the derivatives differ by $\poly(p)\delta^{1/2}$ in Hilbert--Schmidt norm, as $h \le Q^2$. A difference quotient averages first derivatives between the two points. It therefore converges in Hilbert--Schmidt norm and hence in operator norm.

At $(0, 0)$, all three arguments increase with~$d$, so $\nu H = \partial_d K^+_{0,0}$ is symmetric, strictly positive inside the support, and independent of~$h$, which bounds $\ip{f_0}{Hf_0}$ below.

The $v$-derivatives of the three arguments at $(0,0)$ are $2(y-h-z)$, $r(h+z-x)$ and $-r(h+z-y)$. To extract $\nu V$, subtract the derivative kernel with $x,y$ exchanged and divide by two. The rival term thus contains $(2(y-h-z)-2(x-h-z))/2=y-x$. With $F_x=B_r(x,z)$ and $g_x=g(c+(1-r)x+rz)$, we obtain
\begin{equation}\label{eq:skew}
 \nu V(x, y)
 = (y - x)\!\int g(z) F_x F_y\dd F(z)
 + r\!\int \bigl((h + z - x)g_x F_y - (h + z - y)F_x g_y\bigr)\dd\omega(z).
\end{equation}
For $x < y$ in the interior, strict decrease of $g/F$ gives $g_x F_y > F_x g_y$. For Gaussians, the coefficient $\Gamma(x, y) = \int(g_x F_y - F_x g_y)\dd\omega(z)$ multiplying $rh$ in~\eqref{eq:skew} is strictly positive on $x < y$. Folding by skew symmetry yields $\ip{f_1}{\Gamma f_0} = -\int_{x<y}\Gamma\chi\,\dd F(x)\dd F(y) < 0$. All other terms in~\eqref{eq:skew} have bounded norm, so letting $h = Q^2$ grow yields a uniform lower bound on $|\ip{f_1}{Vf_0}|$ for large~$p$. On the disk, $h = 16$ ensures $h + z - x > h + z - y > 0$ on $x < y$, making both integrals in~\eqref{eq:skew} strictly positive there and giving $\ip{f_1}{Vf_0} < 0$ uniformly for fixed~$r$.

\subsection{Why a modal hull has one candidate per span}\label{sec:exclusion}

Condition~1(i) requires us to beat each fixed noncanonical answer, however large their total probability may be.

\paragraph{Gaussian spans.}
Restore the chord test to make lone wins disjoint. Let $J'(x,y)$ be the conditional probability of no lone winner. With probability at least $1-12e^{-32}$ all six vertical displacements are at most~$8$ in modulus, by the normal tail bound $2e^{-8^2/2}$ and a union bound (Appendix~\ref{app:sampling}). Then both blocker thresholds in~\eqref{eq:thresholds} exceed $32-9-2rvh>8$. The higher candidate wins alone if the height difference exceeds $2v(h+17)$. The difference of two independent normal displacements has density at most~$1$, so
\[
 \norm{J'}_{\HS}^2 \le \iint J'\dd F(x)\dd F(y) \le 12e^{-32} + 4v(h + 17) < 10^{-8},
\]
hence $\norm{J'}<10^{-4}$. Fix a noncanonical answer. Missing anchors or incorrect chain order require confinement failure, of probability $o(t^5)$. Otherwise the labels specify which spans, at least one, lack a lone winner. Outside the strips of Section~\ref{sec:chain}, of total probability $o(t^5)$, all tests agree with their ideal versions. Insert $J'$ at each such span and omit the chord test elsewhere, leaving factors of norm at most $\nu+\Op(t)$. The answer has probability at most $10^{-4}(\nu+\Op(t))^{N-1}+o(t^5)<\nu^N/4$. Every canonical answer has probability $P_0+\Op(t)\ge\nu^N/3$ since $P_0\ge\nu^N/2\ge t^{1/20}$.

\paragraph{Beta-disk spans.}
Lowering the blockers until their tests always pass would make $K$ constant. Keep $c=v=d=0$ and $h=16$. The higher candidate reaches height at least $15$, the anchors and blockers at most $2$. A blocker enters the upper hull exactly when above its edge. Give each blocker the sign $+1$ below its edge and $-1$ above. Since $1-F(w)=F(-w)$, given $x,y$ the candidate $B_i^+$ is higher and the blockers have signs $(s_L,s_R)$ with probability
\[
 J_{s_L, s_R}(x, y) = \int F\bigl(s_L((1-r)x + rz)\bigr)\, F\bigl(s_R((1-r)y + rz)\bigr)\dd\omega(z),
 \qquad J_{+,+} = K.
\]
These four probabilities sum to $1/2$. The higher of two independent displacements has distribution function $F^2$ and mean $\bar z=2\int z\dd\omega(z)>0$ by symmetry and nondegeneracy. With one candidate, symmetry gives each blocker a $1/2$ chance to pass after averaging over the anchor. Taking the higher of two raises the edge with positive probability. Put $\phi_\pm(x) = F(\pm x)$ and $\psi_\pm(x) = \pm(\bar{z} - x)g(x)$. With $(f \otimes \tilde{f})(x,y) = f(x)\tilde{f}(y)$, the $1/2$-H\"older bound on $g$ gives the first-order expansion $J_{s_L, s_R} = \frac{1}{2}(\phi_{s_L} + r\psi_{s_L}) \otimes (\phi_{s_R} + r\psi_{s_R})$ up to Hilbert--Schmidt norm $O(r^{3/2})$.

At $r = 0$, $\norm{\phi_+} = \norm{\phi_-}$ and $\ip{\one}{\phi_\pm} = 1/2$, so the four kernels have equal norms and integrals. At first order, $\phi_- = 1 - \phi_+$, $\psi_- = -\psi_+$, and oddness of $xg(x)$ yield $\ip{\phi_+}{\psi_+} - \ip{\phi_-}{\psi_-} = \bar{z}\int g\dd F > 0$ and $\ip{\one}{\psi_+ - \psi_-} = 2\bar{z}\int g\dd F > 0$. Each sign~$-$ thus lowers both the norm and the integral of its factor by at least a constant times~$r$. Hence for some $\kappa > 0$, every kernel $J_{s_L, s_R} \ne K$ obeys $\norm{J_{s_L, s_R}} \le (1 - \kappa r)\nu$ and $\max(\norm{J_{s_L, s_R}\one}, \norm{J_{s_L, s_R}^*\one}) \le (1 - \kappa r)\norm{K\one}$.

With physical shifts and controls, candidates reach at least $15-O(t)$, anchors and blockers less than $2$, so at least one candidate appears. Join the higher candidate to the anchor beyond its rival. The horizontal run exceeds $1/3$ before shifts and $1/4$ after shifts of at most $1/24$. Its endpoint heights above $\ell_i$ differ by at most $19$, so its slope relative to $\ell_i$ lies in $[-76,76]$.

For both candidates to appear, the lower must reach this segment, as blockers only raise the hull. The horizontal separation is at most $u_i^{\mathrm{phys}}+2\epsilon=O(t)$ and $2|d_i|\le2t$, so the vertical displacements must agree to $O(t)$. Independence and the bounded marginal density give this event probability $O(t)$ in each span, and $O(Nt)=o(P_0)$ over all spans.

Any other noncanonical answer has one candidate per span and a blocker. At zero controls insert $J_{s_L,s_R}\ne K$ at spans with blockers. By Cauchy--Schwarz, this gives at most
\[
 \norm{J_1^*\one}\Bigl(\prod_{1 < i < N} \norm{J_i}\Bigr)\norm{J_N\one}
 \le (1 - \kappa r)\norm{K\one}^2 \nu^{N-2}
 \le (1 - \kappa r)(1 + 2\beta^2) P_0,
\]
where the last inequality uses the spectral expansion. Indeed,
\[
 \norm{K\one}^2\nu^{N-2}-P_0
 =\nu^N\sum_{\ell\ge1}\ip{\one}{f_\ell}^2(\lambda_\ell^2-\lambda_\ell^N)
 \le\nu^N\beta^2\le2\beta^2 P_0.
\]
The leading terms cancel because $\lambda_0=1$. Using operator norms at both ends would give only $(1-\kappa r)\nu^N$, above $P_0\approx\frac34\nu^N$. Since $\beta^2=O(r^4)$, one small dyadic $r>0$ leaves a margin of order $rP_0$. Outside strips of total probability $O(Nt)=o(P_0)$, the $O(t)$ changes in thresholds preserve the higher candidate and both blocker signs. The loss persists. The sharper canonical error $o(t^5)$ follows separately from the comparison at the actual controls.

\section{The Cauchy law and other power tails}\label{sec:tails}

For beta-prime laws, polar integration gives $\Prob(\norm{Z}>R)=(1+R^2)^{-\alpha/2}$. Rescaling horizontal slices by $\sqrt{1+x^2}$ gives $g(x)=C_\alpha(1+x^2)^{-(1+\alpha)/2}$ with $g,g'$ bounded. Two difficulties arise. First, even the first moment may be infinite. Second, $g/F$ can increase, so the minors used in Section~\ref{sec:light-spectrum} can change sign. We choose shifts that keep derivatives bounded and add sites that make low anchors and low winners unlikely in a canonical answer. This lets us prove the spectral bounds first on $I=[-c/2,\infty)$, where all arguments $c+(x+z)/2$ are at least $c/2\ge1$.

Fix an integer $b \ge 2$ with $b\alpha > 1$, set $r = 1/2$, choose large integers $B\ge1$ and then $c\ge2$ below, and put $\tau = t^b$, $R = \tau^{-10}$, $h = \tau^{-40}$, $M = \tau^{-150}$, $W = \tau^{-300}$, and $\delta = \tau^{100}$. Here $R$ is for confinement, $h \gg R$ for the chord test, $M \gg h/\delta$ for Lemma~\ref{lem:geom}, and $W$ for negligible horizontal motion. Set $u_i = v_i/h$ when $v_i > 0$ and $u_i = \delta$ when $v_i = 0$, so $0 < u_i \le 3t/h < 1/3$ for large~$p$. For each $1 \le l \le P = p^{b+12}$, put $\delta_l = \delta + l\tau^{125}$ and add to every span three \emph{auxiliary sites} at local coordinates $(\delta_l, -B l^b)$, $(1 - \delta_l, -B l^b)$, and $(1/2 + l\tau^{125}, h - B l^b)$. These $3P$ sites form three columns in each span (Fig.~\ref{fig:tails}), and there are $n = 1 + N(5 + 3P)$ sites in total. Since $u_i \ge \delta$ and $P\tau^{125} = o(\delta)$, the central auxiliaries lie strictly between $B_i^+$ and $B_i^-$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round,>=Latex,every node/.style={text=black}]
\tikzset{
  anc/.style={rectangle,fill=navy,draw=black,thin,minimum size=4.6pt,inner sep=0pt},
  win/.style={circle,fill=pine,draw=black,thin,inner sep=2.0pt},
  riv/.style={circle,draw=ember,fill=white,line width=1.1pt,inner sep=1.9pt},
  blk/.style={draw=black,line width=0.85pt},
  aux/.style={circle,fill=navy,inner sep=1.2pt}
}
\pgfmathsetmacro{\H}{3.30}
\pgfmathsetmacro{\xu}{0.18}
\pgfmathsetmacro{\xW}{5.0*(1 - \xu)}   %
\pgfmathsetmacro{\xR}{5.0*(1 + \xu)}   %
\pgfmathsetmacro{\yMid}{\H*(1 - \xu/(1+\xu))}     %
\pgfmathsetmacro{\yRiv}{\H*(1 - 2*\xu/(1+\xu))}   %
\pgfmathsetmacro{\yBLold}{\H/2}                   %
\pgfmathsetmacro{\yBLnew}{\H*(2.5/\xW)}           %
\pgfmathsetmacro{\yBRold}{\H/2}                   %
\pgfmathsetmacro{\yBRnew}{\H*(2.5/(10-\xW))}      %

\coordinate (AL) at (0,0);
\coordinate (AR) at (10,0);
\coordinate (M)  at (5.0,\H);
\coordinate (W)  at (\xW,\H);
\coordinate (R)  at (\xR,1.30);
\coordinate (BL) at (2.5,0.92);
\coordinate (BR) at (7.5,0.92);

\draw[black!75,semithick] (AL)--(AR);
\draw[navy,dashed,semithick] (AL)--(M)--(AR);
\draw[pine,very thick] (AL)--(W)--(AR);

\draw[black!60,densely dotted,semithick] (W)--(6.45,\H) node[right=2pt,font=\footnotesize] {height $h$};

\draw[black!40,densely dotted,thin] (5.0,0)--(5.0,0.52) (5.0,1.06)--(5.0,\yMid);
\draw[ember,very thick] (5.0,\H)--(5.0,\yMid);
\draw[ember,thick] (4.88,\H)--(5.12,\H) (4.88,\yMid)--(5.12,\yMid);
\node[font=\footnotesize,above=2pt] at (5.0,\H) {$\rho_*$};
\node[font=\scriptsize,below=1pt] at (5.0,0) {midpoint ($\xi=\tfrac{1}{2}$)};

\draw[ember,very thick] (\xR,\H)--(\xR,\yRiv);
\draw[ember,thick] ({\xR-0.12},\H)--({\xR+0.12},\H) ({\xR-0.12},\yRiv)--({\xR+0.12},\yRiv);
\node[font=\footnotesize,above=2pt] at (\xR,\H) {$2\rho_*$};
\draw[black!55,densely dotted,semithick] (R)--(\xR,\yRiv);

\draw[black!60,densely dotted,semithick] (2.5,0.98)--(2.5,\yBLold);
\draw[->,navy,thick] (2.5,\yBLold)--(2.5,\yBLnew);
\draw[black!60,densely dotted,semithick] (7.5,0.98)--(7.5,\yBRnew);
\draw[->,navy,thick] (7.5,\yBRold)--(7.5,\yBRnew);

\node[anc,label={[black]above left:\footnotesize $A_{i-1}$}] at (AL) {};
\node[anc,label={[black]above right:\footnotesize $A_i$}] at (AR) {};
\node[win,label={[black]above left:\footnotesize winner $B_i^+$}] at (W) {};
\node[riv] at (R) {};
\node[font=\footnotesize,anchor=west] at ({\xR+0.08},1.16) {rival $B_i^-$};
\draw[blk] (BL)++(-2.2pt,-2.2pt)--++(4.4pt,4.4pt) (BL)++(-2.2pt,2.2pt)--++(4.4pt,-4.4pt);
\draw[blk] (BR)++(-2.2pt,-2.2pt)--++(4.4pt,4.4pt) (BR)++(-2.2pt,2.2pt)--++(4.4pt,-4.4pt);
\node[font=\footnotesize] at (2.5,0.58) {blocker $C_i^+$};
\node[font=\footnotesize] at (7.5,0.58) {blocker $C_i^-$};

\foreach \p in {(0.20,-0.22),(0.26,-0.46),(0.32,-0.74)} {\node[aux] at \p {};}
\foreach \p in {(9.80,-0.22),(9.74,-0.46),(9.68,-0.74)} {\node[aux] at \p {};}
\foreach \p in {(5.16,2.08),(5.20,1.82),(5.24,1.56)} {\node[aux] at \p {};}

\node[font=\footnotesize,align=center] at (1.12,2.56) {left limit rises\\$+v/2$ to first order};
\node[font=\footnotesize,align=center] at (8.98,2.34) {right limit falls\\$-v/2$ to first order};

\node[font=\footnotesize] at (1.06,-0.52) {$Q_P(x)$};
\node[font=\footnotesize] at (8.94,-0.52) {$Q_P(y)$};
\node[font=\footnotesize] at (4.96,0.78) {$Q_P(z+d-v)$};
\end{tikzpicture}
\caption{How far does the upper edge fall? Take $x=y=z=d=0$ (schematic scales). Both candidate centres have height~$h$. Moving $B_i^+$ left by $u/2$ changes the dashed edges to the solid ones. For $v=hu>0$, measure down from $h$ along the two bars. The drop is $\rho_*=hu/(1+u)$ at the midpoint $\xi=1/2$ and $2\rho_*$ at the rival's abscissa $\xi=(1+u)/2$. The open circle shows the displaced rival $B_i^-$ below the edge. Arrows show the first-order changes at the blockers. Dots represent three columns of $P$ auxiliary sites. In the middle column, site~$l$ is centred at $(1/2+l\tau^{125},\,h-Bl^b)$, just right of the dotted guide. In the ideal model the $P$ tests of a column give one factor~$Q_P$ in~\eqref{eq:tail-kernel}, here $Q_P(0)$ at each end and $Q_P(-v)$ in the middle.}
\label{fig:tails}
\end{figure}

\paragraph{Confinement and canonical approximation (Condition~1(ii)).}
Use $\epsilon_0=\tau^{12}$. Confinement fails with probability at most $nR^{-\alpha}\le nt^{10}$. Nominal horizontal gaps are at least $\tau^{125}$ and normalized motion stays within $\epsilon=2\tau^{290}$, so $E_h=\epsilon_0+2MN\epsilon=O(\tau^{12})$. Since $M\delta/h=\tau^{-10}$ and $R+BP^b+E_h=o(h)$, Lemma~\ref{lem:geom} applies with $s_0=\delta$, $s_{\min}=\delta/2$, including both lines at interior anchors. Both candidates clear the chord.

\subsection{How the auxiliary sites enter the span operator}\label{sec:tail-kernel}

The two outer columns test the anchor heights. The central column tests the winner's height. We compute their contribution at nominal abscissas, using confinement only to bound threshold errors. For a lone left winner $B_i^+$, the $l$th left-anchor auxiliary stays below edge $A_{i-1}B_i^+$ exactly when its vertical displacement is less than $x + B l^b + \frac{2\delta_l}{1-u}(h + d + z - x)$. Omitting the last term shifts the threshold by $O(h\delta)$. The symmetric right-anchor test uses $y$ and $1 + u$, so the two anchor columns contribute $Q_P(x)Q_P(y)$, where $Q_P(s) = \prod_{l=1}^P F(s + B l^b)$. Whenever $j \le P$ and $s \le -B j^b$, the first $j$ factors are at most $F(0) = 1/2$, so $Q_P(s) \le 2^{-j}$.

On edge $B_i^+A_i$, the rival and central auxiliary $l$ lie at fractions $2u/(1+u)$ and $(u+2l\tau^{125})/(1+u)$ from $B_i^+$. Multiply each fraction by $h+d+z-y$ to get the edge drop (Fig.~\ref{fig:tails} with $x=y=z=d=0$). For $v>0$ we have $hu=v$, and at $v=0$ we have $hu=h\delta$. After subtracting nominal heights we use the ideal thresholds $z+2d-2v$ and $z+d-v+Bl^b$, respectively. For the two blockers, $a_\pm=1/2\pm u/2+O(u^2)$ in~\eqref{eq:thresholds} gives $c+(x+z+d+v)/2$ and $c+(y+z+d-v)/2$. Multiplying under the original law yields
\begin{equation}\label{eq:tail-kernel}
\begin{aligned}
 K^+_{v,d}(x, y)
 &= Q_P(x)Q_P(y)\!\int F(z + 2d - 2v)\, Q_P(z + d - v) \\
 &\qquad \cdot F\!\left(c + \frac{x + z + d + v}{2}\right)
   F\!\left(c + \frac{y + z + d - v}{2}\right)\dd F(z),
\end{aligned}
\end{equation}
with $K^-_{v,d} = (K^+_{v,-d})^*$. Reflecting span~$i$ negates $l\tau^{125}$ on the central auxiliaries, shifting their threshold by $O(Ph\tau^{125})$, which is absorbed into $O(h\delta)$ since $P\tau^{125} = o(\delta)$. Since $u\le3/h$ and $R/h = \tau^{30}$, all simplifications cost $O((R + 1)u + h u^2 + h\delta) = O(\tau^{30})$ even after reflection. Section~\ref{sec:chain} then gives Condition~1(ii) with error $n t^{10} + O(n\tau^{12}) < t^5$.

Put $A_z(x) = F(c + (x + z)/2)$ and $\mathrm{d}\omega(z) = F(z)Q_P(z)\dd F(z)$. At zero controls, as in Section~\ref{sec:applications}, $K = \mathcal B\mathcal B^*$ is compact and positive semidefinite, where $\mathcal B : L^2(\mathrm{d}\omega) \to L^2(\mathrm{d}F)$ has the square-integrable kernel $Q_P(x)A_z(x)$. Splitting at $-B l^b/2$ yields $\int(1 - F(x + B l^b))\dd F(x) = O((B l^b)^{-\alpha})$, summing to $O(B^{-\alpha})$ since $b\alpha > 1$. Excluding $x < -c/2$ and $z < -c/2$ gives $\iint(1 - A_z(x))\dd F(x)\dd F(z) = O(c^{-\alpha})$. Summing these deficits yields
\begin{equation}\label{eq:trace}
 \frac{1}{2} - O(B^{-\alpha} + c^{-\alpha})
 \le \ip{\one}{K\one} \le \nu \le \tr K
 = \iint Q_P(x)^2 A_z(x)^2\dd F(x)\dd\omega(z) \le \frac{1}{2}.
\end{equation}
Choose $B$ and then $c$ large enough to keep the deficit below $2^{-5010}$ uniformly in $P$. Then $\nu>0.49$ and $\sum_{\ell\ge1}\lambda_\ell=(\tr K-\nu)/\nu<2^{-5000}$. With $f_0\ge0$, the inequality $\ip{\one}{K\one}\le\nu(\ip{\one}{f_0}^2+\beta)$ gives $\ip{\one}{f_0}^2>0.9$. Each argument of $F$ in~\eqref{eq:tail-kernel} now has constant slopes in $v,d$. Boundedness of $g,g'$ gives first and second derivatives of norm $O((1+P)^2)=\poly(p)$ by the product rule, with no moment assumption. In particular the first derivatives are Lipschitz.

\paragraph{Exclusion of noncanonical answers (Condition~1(i)) and height response.}
For admissible controls, the ideal lone-left and lone-right events in~\eqref{eq:tail-kernel} are disjoint up to ties (each requires its candidate to beat the rival by $2v \ge 0$). Write $J_{v,d}=1-K^+_{v,d}-K^-_{v,d}$ for the kernel of no lone winner. Since $0\le J_{0,0}=1-2K\le1$, we have $\norm{J_{0,0}}_{\HS}^2\le1-2\ip{\one}{K\one}$. The derivative bounds give $\norm{J_{v,d}-J_{0,0}}=\Op(t)$, hence $\norm{J_{v,d}}<\nu/8$. Missing anchors or incorrect chain order require confinement failure. For any other fixed noncanonical answer, insert $J_{v_i,d_i}$ at each span lacking a lone winner and the kernel of the specified winner elsewhere. As in Section~\ref{sec:exclusion}, its probability is at most $t^5 + (\nu/8)(\nu + \Op(t))^{N-1} < \nu^N/4 < \nu^N/3 \le p_s$ for large~$p$, since $p_s=P_0+\Op(t)$ and $P_0\ge\nu^N/2\ge t^{1/20}$.

In $\nu H=\partial_d K^+_{0,0}$ every product-rule term is nonnegative. The blocker derivatives exchange places when we swap $x,y$, so $H=H^*$. For $s\ge0$, $Q_P(s)\ge\prod_{l\ge1}F(Bl^b)>0$ uniformly in $P$, since $\sum_l(1-F(Bl^b))$ converges. Keeping just the rival derivative with $0\le z\le1$ bounds $\nu H(x,y)$ uniformly below by a positive constant for $x,y\ge0$. Cauchy--Schwarz gives $\int_0^\infty f_0\dd F\ge\sqrt{0.9}-\sqrt{1/2}>0$, proving the required lower bound on $\ip{f_0}{Hf_0}$.

\subsection{A common lower bound for the spectral gap and skew coupling}\label{sec:tail-gap}

For the Cauchy marginal, $(g/F)'(-1)=(2/\pi)(1-2/\pi)>0$ but $(g/F)'(0)<0$. The minors of $A_z(x)$ can thus have either sign. On $I$ they are negative. A qualitative gap on $I$ alone would be insufficient. We need a gap and a coupling large enough to survive the return to the whole line.

We will compare two sizes. On $I$, both quantities are at least an inverse power of $c$. Outside $I$, the auxiliary columns reduce the error below \emph{every} inverse power of $c$ once $P$ is large enough.

\paragraph{Cost of restricting to $I$.}
Move the two anchor factors $Q_P$ into the measure $\mathrm{d}\sigma=Q_P^2\dd F$. This changes coordinates in the function space and leaves the displacement law intact. Indeed $Q_P>0$ and $f\mapsto f/Q_P$ maps $L^2(\mathrm{d}F)$ onto $L^2(\mathrm{d}\sigma)$ preserving inner products. Each kernel is divided by $Q_P(x)Q_P(y)$. With $g_z(x)=g(c+(x+z)/2)$, the new kernels are
\[
 K(x,y)=\int A_z(x)A_z(y)\dd\omega(z),\qquad
 \nu V(x,y)=\tfrac12\int\bigl(g_z(x)A_z(y)-A_z(x)g_z(y)\bigr)\dd\omega(z).
\]
Only the two blocker shifts with slopes $\pm1/2$ survive in the skew part. Restrict $x,y,z$ to $I$ and extend by zero to obtain $K_I,V_I$ respectively. Thus $V_I$ already includes the factor $\nu$.

Put $j=\lfloor(c/(4B))^{1/b}\rfloor$ and take $P\ge j$. For $s<-c/2$, we have $s\le-Bj^b$, so $Q_P(s)\le2^{-j}$. Hence $\sigma(I^c)\le2^{-2j}$ and $\omega(I^c)\le2^{-j}$. The integrands are bounded, so the two Hilbert--Schmidt errors are $O(2^{-j/2})$, smaller than every inverse power of $c$ for fixed $B$.

\paragraph{Signs and sizes on $I$.}
Here $\gtrsim$ hides a positive constant factor independent of $c$ and $P$. For $s \ge 1$, $-(\log F)''(s) \ge -g'(s) \gtrsim (1 + s)^{-\alpha-2}$. For $x<y$ and $z<w$ in $I$, let $q > 0$ be the integral of $-(\log F)''(c + (x' + z')/2)/4$ over $(x', z') \in [x,y]\times[z,w] \subset I^2$. Then $A_w(x)A_z(y) = e^q A_z(x)A_w(y)$. Since $e^q - 1 \ge q$ and $A_z(x), A_w(y) \ge 1/2$, the $2\times 2$ minor $\mathcal{D}(x,y;z,w) = A_z(x)A_w(y) - A_w(x)A_z(y)$ satisfies
\begin{equation}\label{eq:minor}
 -\mathcal{D}(x, y; z, w)
 \gtrsim \frac{(y - x)(w - z)}{\bigl(1 + c + \max(|x|, |y|, |z|, |w|)\bigr)^{\alpha+2}}.
\end{equation}
Also $V_I(x,y)>0$ for $x<y$ in $I$ since $g/F$ decreases at the two arguments. Write $\theta_0\ge\theta_1\ge\cdots$ and $u_0,u_1,\ldots$ for the eigenvalues and orthonormal eigenfunctions of $K_I$. As in Section~\ref{sec:light-spectrum}, use the ordered pairs $\Omega=\{(x,y)\in I^2:x<y\}$ with $\rho=(\sigma\otimes\sigma)|_\Omega$. The kernel $\mathcal E$ in~\eqref{eq:exterior} now integrates over $z<w$ in $I$. Its two largest eigenvalues are $\Lambda=\theta_0\theta_1$ and $\Lambda'=\theta_0\theta_2$.

For \emph{all} $X,Y\in\Omega$, $\mathcal E(X,Y)\ge0$ because each integrand is a product of two negative minors. To bound $\Lambda$ below, take $X,Y$ in $[0,1]\times[2,3]$ and integrate over $(z,w)$ in that same rectangle. The rectangle has uniformly positive mass under both $\rho$ and $\omega\otimes\omega$ since $Q_P$ is bounded below on $[0,\infty)$. By~\eqref{eq:minor} each minor has magnitude $\gtrsim c^{-(\alpha+2)}$. Testing on the rectangle's indicator gives $\Lambda\gtrsim c^{-2(\alpha+2)}$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round,>=Latex,every node/.style={text=black}]
\begin{scope}[shift={(0,0)}]
  \fill[mint] (0,0.48)--(0,3.08)--(2.60,3.08)--cycle;
  \fill[pattern=north east lines,pattern color=ember!75] (0,0)--(0,0.48)--(2.60,3.08)--(3.08,3.08)--cycle;
  \fill[black!10] (0,3.08) rectangle (3.08,3.58);
  \draw[->,black,semithick] (-0.15,0)--(3.80,0) node[right,font=\footnotesize] {$x$};
  \draw[->,black,semithick] (0,-0.15)--(0,3.92) node[above,font=\footnotesize] {$y$};
  \draw[black,dashed,semithick] (0,0)--(3.65,3.65);
  \draw[pine,very thick] (0,3.08)--(2.60,3.08)--(0,0.48);
  \draw[black!70,densely dotted,semithick] (2.60,3.08)--(3.08,3.08)--(3.08,0);
  \draw[->,navy,thick] (1.54,3.58)--(1.54,3.94);
  \node[font=\footnotesize] at (1.54,3.33) {discarded tail};
  \node[font=\small\bfseries] at (0.78,2.30) {$G$};
  \node[font=\footnotesize,rotate=45] at (2.56,2.16) {$x=y$};
  \draw[ember,very thick] (1.12,1.12)--(1.12,1.60);
  \draw[ember,thick] (1.03,1.12)--(1.21,1.12) (1.03,1.60)--(1.21,1.60);
  \draw[black,semithick] (1.12,1.36)--(2.06,0.50)--(3.18,0.50) node[right=2pt,font=\footnotesize,text=black] {$y-x=c^{-\ell}$};
  \node[font=\footnotesize,below=2pt] at (0,0) {$-c/2$};
  \node[font=\footnotesize,left=2pt] at (0,0) {$-c/2$};
  \node[font=\footnotesize,below=2pt] at (3.08,0) {$c^{\ell}$};
  \node[font=\footnotesize,left=2pt] at (0,3.08) {$c^{\ell}$};
  \node[font=\small] at (1.80,-0.78) {(a) Retain pairs with $y-x \ge c^{-\ell}$};
\end{scope}

\begin{scope}[shift={(6.15,0.72)}]
  \fill[tint] (2.30,0.95) rectangle (4.60,1.90);
  \fill[tint] (0,0) rectangle (2.30,0.95);
  \draw[navy,thick] (0,0) rectangle (4.60,1.90);
  \draw[navy,semithick] (2.30,0)--(2.30,1.90) (0,0.95)--(4.60,0.95);
  \node[font=\footnotesize] at (2.30,2.86) {Integrated gain for points $X,Y\in G$ ($\int_G f\,\dd\rho = 0$)};
  \node[font=\footnotesize] at (1.15,2.24) {$f(Y)>0\ (G_+)$};
  \node[font=\footnotesize] at (3.45,2.24) {$f(Y)<0\ (G_-)$};
  \node[font=\footnotesize,left=4pt] at (0,1.42) {$f(X)>0\ (G_+)$};
  \node[font=\footnotesize,left=4pt] at (0,0.47) {$f(X)<0\ (G_-)$};
  \node[font=\footnotesize] at (1.15,1.42) {$0$};
  \node[font=\footnotesize] at (3.45,1.42) {$\ge 2 m_G a_G^2$};
  \node[font=\footnotesize] at (1.15,0.47) {$\ge 2 m_G a_G^2$};
  \node[font=\footnotesize] at (3.45,0.47) {$0$};
  \node[font=\footnotesize] at (2.30,-0.62) {$2m_G a_G^2 + 2m_G a_G^2 = 4 m_G a_G^2 = m_G\bigl(\int_G |f|\,\dd\rho\bigr)^2$};
  \node[font=\small] at (2.30,-1.50) {(b) Count both orders of opposite signs};
\end{scope}
\end{tikzpicture}
\caption{Lower bound for the spectral gap in Section~\ref{sec:tail-gap}. In~(a), $G$ keeps ordered pairs $X=(x,y)\in[-c/2,c^\ell]^2$ with $y - x \ge c^{-\ell}$, discarding the grey tail $y>c^\ell$ and hatched strip $0<y-x<c^{-\ell}$. In~(b), take $X,Y\in G$. Replacing $f$ by $|f|$ increases the product $f(X)f(Y)$ by $2|f(X)f(Y)|$ on each shaded opposite-sign block ($G_+\times G_-$ and $G_-\times G_+$). As $\int_G f\,\dd\rho=0$, each sign has mass $a_G=\int_{G_\pm}|f|\,\dd\rho$. On $G\times G$ the kernel is at least $m_G=\inf_{G\times G}\mathcal E>0$, so each block gains at least $2m_Ga_G^2$. Elsewhere $\mathcal E\ge0$ prevents any loss.}
\label{fig:gap}
\end{figure}

\paragraph{Where the eigenfunctions have mass.}
For a unit eigenfunction $f$ of $\mathcal E$ of eigenvalue at least $\Lambda/2$, the eigenvalue equation gives $\norm{f}_\infty\le2\norm{\mathcal E}_\infty\norm{f}_1/\Lambda=O(1/\Lambda)$ since $0\le \mathcal E\le1$ by the determinant formula, $\sigma(I)\le1$ and $\rho(\Omega)\le1$. The same bound holds for a unit combination of two such orthonormal eigenfunctions, since the absolute coefficients sum to at most $\sqrt2$.

Choose an integer $\ell$ with $\ell\min(1,\alpha)>4(\alpha+2)$ and keep $G=\{(x,y)\in\Omega:y\le c^\ell,\ y-x\ge c^{-\ell}\}$ (Fig.~\ref{fig:gap}(a)). Since $\mathrm{d}\sigma\le\mathrm{d}F$, the diagonal strip has mass $O(c^{-\ell})$ by bounded density, and the tail has mass $O(c^{-\ell\alpha})$. Thus $\rho(\Omega\setminus G)=o(\Lambda^2)$. Multiplying by $\norm{f}_\infty^2$ shows that less than half the squared norm is lost. Consequently $\int_G|f|\dd\rho\ge\int_G f^2\dd\rho/\norm{f}_\infty\gtrsim\Lambda$.

On $G$ the coordinates are $O(c^\ell)$ and their difference is at least $c^{-\ell}$. Keeping $(z,w)\in[0,1]\times[2,3]$ in~\eqref{eq:exterior} again, \eqref{eq:minor} bounds $m_G=\inf_{G\times G}\mathcal E$ below by an inverse power of $c$. The same holds for $\inf_G V_I$. Keep $z\in[0,1]$ and write $g_z(x)A_z(y)-A_z(x)g_z(y)$ as $A_z(x)A_z(y)$ times the integral of $-(\log F)''$ from $c+(x+z)/2$ to $c+(y+z)/2$.

\paragraph{The gap and the coupling on $I$.}
If $\Lambda'<\Lambda/2$ the gap is immediate. Otherwise two orthonormal eigenfunctions for $\Lambda,\Lambda'$ span a plane. In it choose a unit vector $f$ orthogonal to the indicator of $G$. Thus $\int_G f\dd\rho=0$, so the positive and negative parts on $G$ each have mass $a_G=\tfrac12\int_G|f|\dd\rho$. Replacing $f$ by $|f|$ gains at least $2m_Ga_G^2$ on each opposite-sign block in Fig.~\ref{fig:gap}(b) and loses nothing elsewhere because $\mathcal E\ge0$ on all of $\Omega^2$. The quotient of $f$ is at least $\Lambda'$, and that of $|f|$ at most $\Lambda$. Hence
\[
 \Lambda-\Lambda'\ge\ip{|f|}{\mathcal E|f|}-\ip{f}{\mathcal E f}
 \ge4m_Ga_G^2\gtrsim m_G\Lambda^2.
\]
Dividing by $\theta_0\le1$ gives an inverse-power lower bound on $\theta_1-\theta_2$. As in Section~\ref{sec:light-spectrum}, choose the sign of $u_1$ so the unit top eigenfunction $\chi(x,y)=u_0(x)u_1(y)-u_1(x)u_0(y)$ is positive almost everywhere. Folding along the diagonal gives $|\ip{u_1}{V_I u_0}|=\int_\Omega V_I\chi\dd\rho\ge(\inf_G V_I)\int_G\chi\dd\rho$, also at least an inverse power of $c$.

\paragraph{Returning to the whole line.}
Let $\xi=\max(\norm{K-K_I},\norm{\nu V-V_I})$. The gaps involve only eigenvalues. The coupling also involves the eigenfunctions, so we must control their motion. For $i=0,1$, let $f_i$ denote the eigenfunctions of $K$ in the new coordinates. The min--max bound gives $|\nu\lambda_i-\theta_i|\le\xi$, so by~\eqref{eq:trace} the gap $\theta_0-\theta_1$ stays above a positive constant. Let $\gamma_i$ be the distance from $\theta_i$ to zero and the other eigenvalues of $K_I$. Since $Kf_i=\nu\lambda_i f_i$,
\[
 \norm{(K_I-\theta_i)f_i}\le\norm{(K_I-K)f_i}+|\nu\lambda_i-\theta_i|\le2\xi .
\]
Expand $f_i=a u_i+f_i^\perp$ with $f_i^\perp\perp u_i$ and choose signs so $a\ge0$. The operator $K_I-\theta_i$ kills $u_i$ and scales each remaining component, including the null space of $K_I$, by at least $\gamma_i$ in modulus. Hence $\gamma_i\norm{f_i^\perp}\le2\xi$ and $\norm{f_i-u_i}^2=2(1-a)\le2(1-a^2)\le8\xi^2/\gamma_i^2$.
 
On the whole line $\nu(\beta-\lambda_2)\ge\theta_1-\theta_2-2\xi$. Replacing the operator and then the two unit vectors gives
\[
 \bigl|\nu\ip{f_1}{Vf_0}-\ip{u_1}{V_Iu_0}\bigr|
 \le \xi+\norm{V_I}\bigl(\norm{f_0-u_0}+\norm{f_1-u_1}\bigr).
\]
Fix $B$ as in~\eqref{eq:trace}. The norm of $V_I$ stays bounded, and $\xi$ decreases faster than every inverse power of $c$, while $\gamma_0,\gamma_1$ and the absolute coupling on $I$ are at least inverse powers of $c$. Fix $c$ large enough to retain half of both lower bounds for every $P\ge j$. Finally take $p$ large enough that $P=p^{b+12}\ge j$. Dividing by $\nu\le1/2$ gives the uniform bounds of Conditions~2 and~3.

\section{Computing the centres and the threshold}\label{sec:computation}

Two precisions serve different purposes. At $q=p+6\le3(p+2)$ we approximate $K$ within $2^{-q}$ in operator norm by an operator $A$ of rank at most $Cq^{b+1}$ for a fixed integer $C\ge1$. Set $C_0=3^{b+1}C$ so $L_p\ge Cq^{b+1}$. A unit vector $f$ orthogonal to the range of $A$ satisfies $\ip{f}{Kf}=\ip{f}{(K-A)f}\le2^{-q}$. The min--max principle of Section~\ref{sec:light-spectrum} gives $\lambda_{L_p}\le 2^{-q}/\nu\le2^{-p-3}$. This bounds the number of directions a group must handle.

At $q=20Q$ we need accuracy $t^{12}$. A change of measure lets us integrate exactly.

\begin{lemma}\label{lem:bits}
Fix $b,C_0$ as in Theorem~\ref{thm:criterion}. Suppose one polynomial-time algorithm, given $p$ in unary, tabulates a function $\widehat e$ and four kernels as piecewise polynomials with rational coefficients. The pieces lie on bounded rational intervals and their product rectangles, with zero extension elsewhere. Degrees and bit lengths are polynomial in $p$.
For each sufficiently large $p$, let $K=K_p$ be compact and self-adjoint on the real space $L^2(\mathrm{d}F)$ with $\ip{f}{Kf}\ge0$ for all $f$ and $1/8\le\nu=\norm{K}\le1/2$. Assume $g>0$ almost everywhere on the intervals. Under the isometry $f\mapsto\sqrt{g}\,f$ onto $L^2(\{g>0\},\mathrm{d}x)$, suppose the data approximate $\one,K,\nu S,\nu V,\nu H$ within $t^{12}$ in $L^2$ norm for the vector and operator norm for the kernels.
In polynomial time we can then estimate the eigenvalues $\lambda_1,\ldots,\lambda_{L_p}$ of $K/\nu$ within $t^5$ as in Condition~4(a). We can also evaluate any polynomial-length product of the four approximants between copies of $\widehat e$ exactly in polynomial time, including the empty product.
\end{lemma}

\begin{proof}
Refine the intervals into disjoint cells of positive length. The monomials up to the required degree on each cell form a linearly independent basis $(e_i)$ since a nonzero polynomial has finitely many roots. Exact integration gives the rational Gram matrix $G=(\ip{e_i}{e_j})$. For $f$ with coordinates $a$, we have $(\ip{e_i}{f})_i=Ga$. Thus a kernel with coefficients $B$ in the basis $e_i(x)e_j(y)$ acts by $BG$ and vanishes on the orthogonal complement.
For the spectral calculation only, let $B$ be the symmetric part of the coefficient matrix for $\widehat K$. The resulting operator $\widetilde K=(\widehat K+\widehat K^*)/2$ still has error at most $t^{12}$ since $K=K^*$.

To count eigenvalues of $\widetilde K$ above $\xi>0$, write $G=R^\top R$ with $R$ invertible. In coordinates $Ra$, we have $\norm{Ra}^2=a^\top Ga$ and $BG$ becomes $RBG R^{-1}=RBR^\top$. Since
\[
 GBG-\xi G=R^\top(RBR^\top-\xi I)R,
\]
Sylvester's law of inertia~\cite[(3.2)]{ouellette} gives the same number of positive eigenvalues for $GBG-\xi G$ and $RBR^\top-\xi I$. The first matrix thus gives the required count without computing $R$.

Clear denominators with a positive multiplier. In the resulting integer matrix $A$, use symmetric elimination. Pivot on a nonzero diagonal entry. If the diagonal vanishes, any nonzero off-diagonal entry gives a $2\times2$ pivot with one eigenvalue of each sign. Stop at a zero matrix. After eliminating a nonsingular principal block $E=A[I,I]$, the Schur complement~\cite[Theorem~3.1]{ouellette} has entries $\det A[I+i,I+j]/\det E$ (append row $i$ and column $j$, clear the last row and expand along it). By \href{https://dlmf.nist.gov/1.3.E9}{Hadamard's bound}~\cite{dlmf}, each determinant is bounded in modulus by the product of its row norms, so the intermediate bit lengths are polynomial.

For each $0 \le j \le L_p$, bisect $\xi \in [0, 1]$ to width $t^{12}$, moving the left endpoint to $\xi$ whenever the positive inertia exceeds~$j$. Count with multiplicities and pad the positive list with zeros.

By spectral expansion the count above $s>0$ is the largest dimension of a subspace on which $\ip{f}{\widetilde K f}>s\norm{f}^2$ for all $f\ne0$. If $s>t^{12}$, the same subspace works for $K$ at $s-t^{12}$. Interchanging the operators bounds each error by $t^{12}$ even with zero padding. Bisection adds at most $t^{12}$. Dividing by the estimate for $j=0$ gives error below $t^5$ since $\nu\ge1/8$.
If $\widehat e$ has coordinates $a$, the exact scalar is $a^\top G(B_1G)\cdots(B_mG)a$ using the original coefficient matrices. One common denominator per matrix keeps bit lengths polynomial.
\end{proof}

The algorithms check the input ranges first and return a fixed output outside them. Under $f \mapsto \sqrt{g}\, f$, a kernel $J(x, y)$ becomes $\sqrt{g(x)}J(x, y)\sqrt{g(y)}$, $\one$ becomes $\sqrt{g}$, and $g(z)\dd z$ enters the $z$-integral. Divide each axis at rational \emph{knots} and call a product of the resulting intervals a \emph{box}. For an argument~$s$ of $F$ or~$g$, let $\bar{s}$ be its value at the centre of the box (for Gaussians, take one box and $\bar{s} = 0$). Integrating the approximants to $g$ cell by cell estimates $F(s) = 1/2 + \int_0^{\bar{s}} g + \int_{\bar{s}}^s g$, and integrating over~$z$ leaves a polynomial in $(x, y)$ on each rectangle. We compute rational powers by bisection after clearing the denominator of the exponent. One common denominator per polynomial keeps the bit length polynomial, because the sum of absolute coefficients is submultiplicative.

Lemma~\ref{lem:bits} gives Condition~4(a)--(b). For~(c), both end vectors $(\widehat K^*)^{i-1}\widehat e$ and $\widehat K^{N-i}\widehat e$ have norm at most $2$ since $\norm{\widehat K}<1$. Approximating $\overline K_v$ within $2^{-q}$ thus costs at most $4\cdot 2^{-q}<t^{12}$ at $q=20Q$. For Gaussians and power tails the same construction handles $K^+_{v,0}$ and its adjoint.

\begin{proposition}\label{prop:gaussian-bits}
The standard planar Gaussian construction satisfies the rank bound and Condition~4 of Theorem~\ref{thm:criterion} with $b = 2$.
\end{proposition}

\begin{proof}
Restrict $x, y, z$ to $[-R_q, R_q]$ with $R_q = 8(q + 1)$ and extend by zero. Before the isometry, the integrands of~\eqref{eq:light} and its first derivatives are $O(1 + h + |x| + |y| + |z|)$. By Cauchy--Schwarz in~$z$, the squared Hilbert--Schmidt error is at most the integral of their squares outside $[-R_q, R_q]^3$. Cauchy--Schwarz against the normal tail then gives $O((1 + h)e^{-R_q^2/8})$ for the kernels and vectors. On this cube, every argument has modulus at most $M' = 100(1 + c + R_q + h)$ (with $h = 0$ for $K$ alone, as $h$ cancels at zero controls).

Since $e^j\ge j^j/j!$, Taylor approximation of $e^{-s}$ on $[0, (M')^2]$ through degree~$j$ has error at most $(e(M')^2/(j+1))^{j+1}$, so degree $O((M')^2 + q)$ approximates $g$ and $\sqrt{g}$ to $2^{-4q}$ (at $s = x^2/2$ and $x^2/4$), with $\pi/4 = \arctan(1/2) + \arctan(1/3)$ evaluated by geometric series. The polynomial factors from integration leave total error below $2^{-q}$. At $q = p + 6$, $M' = O(q)$ gives rank $O(q^2)$ (only the degree in the output variable matters), while at $q = 20Q$ the degree stays polynomial even with $h = Q^2$.
\end{proof}

\begin{proposition}\label{prop:disk-bits}
For every fixed rational $a \ge 0$, the planar beta-disk construction satisfies the rank bound and Condition~4 of Theorem~\ref{thm:criterion} with $b = 2$.
\end{proposition}

\begin{proof}
To control endpoint singularities at $\pm 1$, partition each half of $[-1, 1]$ into the $16q$ dyadic intervals $2^{-j-1} \le 1 - |x| \le 2^{-j}$ ($0 \le j < 16q$). On the two remaining strips $1 - |x| < 2^{-16q}$, set $g, \sqrt{g}$ to~$0$ and $F$ to its nearer endpoint value (using exact values of $F$ outside $[-1, 1]$). Since $\sqrt{g(x)} = O((1 - |x|)^{1/4})$, the uniform error there is $O(2^{-4q})$. On any grid interval with midpoint $\bar{x}$, $|x - \bar{x}| \le (1 - |\bar{x}|)/3$, and by concavity of $1 - |x|$ every convex combination~$s$ of coordinates (all arguments at zero controls, including derivatives) obeys $|s - \bar{s}| \le (1 - |\bar{s}|)/3$.

Expanding $(1 - s^2)^\theta = (1 - s)^\theta(1 + s)^\theta$ ($\theta = a + 1/2$ or $(a+1/2)/2$) by the \href{https://dlmf.nist.gov/4.6.E7}{binomial series}~\cite{dlmf} about $\bar{s}$ gives a relative variable of modulus at most $1/3$, so $O(q)$ terms give error $O(2^{-4q})$. Use $O(q)$ fractional bits for the scalar powers $(1\pm\bar s)^\theta$ and exact rationals for the relative variables and binomial coefficients. Expanded coefficients can need more bits, but only polynomially many since $O(q)$ factors each have polynomial bit length. Integrating the unnormalized density along the grid gives $b_a^{-1}$ (bounded below on $[-1/2, 1/2]$) and then~$F$. On discarded strips the factors $\sqrt{g(x)}$, $\sqrt{g(y)}$ or $g(z)$ keep the integrand $O(2^{-4q})$. Integrating in~$z$ over $O(q)$ intervals of degree $O(q)$ gives error below $2^{-q}$ and rank $O(q^2)$.

At $v=d=0$ all arguments are convex combinations of coordinates, which kept $|s - \bar{s}|$ small. At $v > 0$, Condition~4(c) needs one more step, since blocker arguments have the extra term $(a_\pm - r)h$ and can cross a knot inside a box. Holding $z$ fixed in~\eqref{eq:light} at $d = 0$ separates the inner product between the piecewise polynomials $\varphi_0 = (\widehat{K}^*)^{i-1}\widehat{e}$ and $\psi_0 = \widehat{K}^{N-i}\widehat{e}$ into
\begin{equation}\label{eq:slicing}
\begin{aligned}
 &\int_{-1}^1 g(z)\, U(z)\, V_0(z)\dd z,
 \qquad U(z) = \int_{-1}^1 \varphi_0(x)\sqrt{g(x)}\, F\bigl(L_{a_+}(x, z)\bigr)\dd x, \\
 &V_0(z) = \int_{-1}^1 \psi_0(y)\sqrt{g(y)}\, F\bigl(L_{a_-}(y, z)\bigr)\,
   F\!\left(z + \frac{2v(y - h - z)}{1 + v}\right)\dd y.
\end{aligned}
\end{equation}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round,>=Latex,every node/.style={text=black}]
\begin{scope}[shift={(0,0)}]
  \fill[tint] (0,1.58)--(0,2.92)--(2.55,1.58)--cycle;
  \fill[warm] (2.55,1.58)--(5.10,0.24)--(5.10,1.58)--cycle;
  \draw[->,black,semithick] (-0.22,0)--(5.45,0) node[right,font=\footnotesize] {$z$};
  \draw[->,black,semithick] (0,-0.15)--(0,3.25) node[above,font=\footnotesize] {$x$};
  \draw[navy,very thick] (0,1.58)--(5.10,1.58);
  \draw[pine,very thick] (0,2.92)--(5.10,0.24);
  \draw[black!75,dashed,semithick] (2.55,0)--(2.55,1.58);
  \draw[ember,densely dotted,thick] (0.72,0)--(0.72,2.98);
  \draw[ember,densely dotted,thick] (3.92,0)--(3.92,2.98);
  \fill[navy,draw=black,thin] (2.55,1.58) circle (2.3pt);
  \node[font=\footnotesize,left=3pt] at (0,1.58) {$x_0$};
  \node[font=\footnotesize,below=2pt] at (0.72,0) {$z_1$};
  \node[font=\footnotesize,below=2pt] at (2.55,0) {$z_0$};
  \node[font=\footnotesize,below=2pt] at (3.92,0) {$z_2$};
  \node[font=\footnotesize\bfseries] at (2.15,2.92) {$x = x_{\mathrm{m}}(z)$};
  \node[font=\small] at (2.55,-0.80) {(a) Crossing at $1/4<z_0<1/2$};
\end{scope}

\begin{scope}[shift={(7.15,0)}]
  \draw[black!55,dashed,thin] (0.78,1.58)--(2.42,1.58);

  \draw[->,black,semithick] (0,0)--(0,3.25) node[above,font=\footnotesize] {$x$};
  \draw[->,black,thick] (0,0.12)--(0,0.68);
  \draw[navy,line width=4.0pt] (0,1.58)--(0,2.54);
  \draw[black,thick] (-0.15,1.58)--(0.15,1.58) (-0.15,2.54)--(0.15,2.54);
  \node[font=\footnotesize,right=4pt] at (0,1.58) {$x_0$};
  \node[font=\footnotesize,right=4pt] at (0,2.54) {$x_{\mathrm{m}}(z_1)$};
  \node[font=\footnotesize\bfseries,left=4pt] at (0,1.58) {first};
  \node[font=\footnotesize,left=4pt] at (0,2.54) {second};
  \node[font=\footnotesize,below=2pt] at (0,0) {$z_1 < z_0$};

  \draw[->,black,semithick] (3.75,0)--(3.75,3.25) node[above,font=\footnotesize] {$x$};
  \draw[->,black,thick] (3.75,0.12)--(3.75,0.68);
  \draw[ember,line width=4.0pt] (3.75,0.86)--(3.75,1.58);
  \draw[black,thick] (3.60,0.86)--(3.90,0.86) (3.60,1.58)--(3.90,1.58);
  \node[font=\footnotesize,right=4pt] at (3.75,1.58) {$x_0$};
  \node[font=\footnotesize,right=4pt] at (3.75,0.86) {$x_{\mathrm{m}}(z_2)$};
  \node[font=\footnotesize,left=4pt] at (3.75,1.58) {second};
  \node[font=\footnotesize\bfseries,left=4pt] at (3.75,0.86) {first};
  \node[font=\footnotesize,below=2pt] at (3.75,0) {$z_2 > z_0$};

  \node[font=\small] at (1.88,-0.80) {(b) Read each slice upward};
\end{scope}
\end{tikzpicture}
\caption{Splitting $U(z)$ in~\eqref{eq:slicing} where a breakpoint meets a knot (schematic scales). In~(a), solve $L_{a_+}(x,z)=s_0$ for $x$ to get the moving breakpoint $x_{\mathrm m}(z)$. It meets the fixed knot $x_0$ when $x_{\mathrm m}(z_0)=x_0$. The dotted verticals mark two slices. In~(b), read each thick part upward. At $z_1 < z_0$ the lower limit~$x_0$ comes first ($x_0 < x_{\mathrm{m}}(z_1)$), and at $z_2 > z_0$ the moving limit does ($x_{\mathrm{m}}(z_2) < x_0$). Splitting~$z$ at~$z_0$ fixes the order of the limits on each side, so the piecewise polynomials integrate explicitly.}
\label{fig:slicing}
\end{figure}
Using the scalar grid approximations at each argument, every breakpoint in $U(z)$ or $V_0(z)$ is an affine function of~$z$ (including fixed knots). Split $z \in [-1, 1]$ at all grid knots, at intersections of nonparallel lines within the $x$-list or $y$-list, and at knots of $z$-only arguments. For instance, on a used span with $r = 2^{-j}$ ($j \ge 5$, $j + 1 \le 16q$), $L_{a_+}(x, z)$ reaches the knot $s_0 = 1 - 2^{-j}$ at $x_{\mathrm{m}}(z) = (s_0 - a_+ z - (a_+ - r)h)/(1 - a_+)$, which meets the next knot $x_0 = 1 - 2^{-j-1}$ at $z_0 = x_0 - (1 - v)/2 - vh \in (1/4, 1/2)$ inside one grid interval (Fig.~\ref{fig:slicing}).

Between the quadratically many rational crossings (of polynomial bit length), each open $z$-subinterval fixes the order of breakpoints in $x$ and in~$y$, so integration between affine limits gives exact rational polynomials in~$z$. Integrating $gUV_0$ and, for $\overline{K}_v$, averaging with $\psi_0, \varphi_0$ swapped gives kernel error $O(2^{-4q})$. As $\norm{\varphi_0}, \norm{\psi_0} \le 2$, the total is below $t^{12}$ at $q = 20Q$.
\end{proof}

\begin{proposition}\label{prop:tails-bits}
For every fixed rational $\alpha > 0$, the planar beta-prime power-tail construction satisfies the rank bound and Condition~4 of Theorem~\ref{thm:criterion} with the chosen $b \ge 2$ ($b\alpha > 1$).
\end{proposition}

\begin{proof}
We bound in turn the errors of truncation, grid approximation, multiplication, and integration over~$z$. Pick an integer $L'$ with $L'\alpha > 10$ and set $A_q = 2B(8q)^b + 4$ and $U_q = 2^{L'q}$. For large~$p$, $P=p^{b+12}\ge8q$ for both $q=p+6$ and $q=20p^{b+10}$, and for $s \le -A_q + 2$ the first $8q$ factors of $Q_P(s)$ are at most $1/2$, giving $Q_P(s) \le 2^{-8q}$ and $|Q'_P(s)| \le P\norm{g}_\infty 2^{1-8q}$ (covering $Q_P(z - v)$). Since $1 - F(U_q) = O(2^{-10q})$, truncating all variables to $[-A_q, U_q]$ costs $O((1 + P)^2 2^{-4q})$ in kernel norm by Cauchy--Schwarz (truncating $\sqrt{g}$ symmetrically to $[-U_q, U_q]$).

Here $g$ is smooth on the whole line. The grid below keeps the binomial series convergent throughout each box, without the moving cuts of Fig.~\ref{fig:slicing}. Use step $1/32$ on $[-A_q, 8(A_q + c + 2)]$ and geometric ratio $65/64$ up to $U_q$ (adding left geometric intervals for $\sqrt{g}$ alone), yielding $O(q^b)$ intervals per axis. On each box, every argument~$s$ in~\eqref{eq:tail-kernel} obeys $|s - \bar{s}| \le (1 + |\bar{s}|)/8$. Let $X$ be the largest centre of a coordinate entering~$s$. If $X$ lies on the uniform part, then $|s - \bar{s}| \le 1/64$. Otherwise $X \ge 8(A_q + c + 2)$, its coefficient in $s$ is at least $1/2$, and any other coordinate is at least $-A_q$. As the shifts $Bl^b$ are positive, $1 + |\bar{s}| \ge (X - A_q)/2 \ge 7X/16$, and $|s - \bar{s}| \le X/64$.

Hence $|(1 + s^2)/(1 + \bar{s}^2) - 1| \le 2\sqrt{2}/8 + 2/64 < 1/2$, so the \href{https://dlmf.nist.gov/4.6.E7}{binomial series}~\cite{dlmf} approximates $g$ and $\sqrt{g}$ to $2^{-C_1q}$ in degree $O(q)$ for any fixed~$C_1$.

Integrating the unnormalized density $(1 + s^2)^{-(1+\alpha)/2}$ on $[-2^{L''q}, 2^{L''q}]$ ($L''\alpha > C_1 + 2$) with integrand error $2^{-(C_1+L''+3)q}$ estimates the positive constant $1/C_\alpha$, so inversion gives $C_\alpha$ (up to a constant factor in error) and bisection gives $\sqrt{C_\alpha}$. Integrating along the grid on $[-2U_q, 2U_q]$ with $L' + 3$ extra bits per unit of~$q$ yields $F$ to $2^{-C_1q}$.

For the rank bound at $q = p + 6$, keep $Q_P$ and $\omega$ exact in the Gram map $(x, z) \mapsto Q_P(x)A_z(x)$ from $L^2(\mathrm{d}\omega)$ to $L^2(\mathrm{d}F)$, truncate to $[-A_q, U_q]$, and approximate only $A_z(x)$ to $2^{-4q}$. Both the map and $K$ change by $O(2^{-4q})$ in Hilbert--Schmidt norm, and the range lies in the span of $Q_P(x)x^j$ ($j = O(q)$) on each of $O(q^b)$ intervals. The rank is thus $O(q^{b+1})$, independent of~$P$, hence the exponent $b+1$ in~$L_p$.

At the finer precision we need actual rational coefficients, so we now also approximate $Q_P$. Take $q=20Q$ and approximate each factor after the isometry to $2^{-C_1q}$ with $C_1 > 2L' + 10$. Replacing the $O(P)$ factors one at a time costs $O(P 2^{-C_1q}(1 + 2^{-C_1q})^{O(P)})$ at each point, times polynomial factors for derivatives. The integral over~$z$ and the Hilbert--Schmidt norm multiply this by at most $(2U_q)^2 = 2^{2L'q+2}$. Adding the truncation error keeps the total below $2^{-q}$, on polynomially many boxes in degree $O((1 + P)q)$.
\end{proof}

\subsection{Linear images and general position}\label{sec:linear-gp}

To finish Theorems~\ref{thm:main} and~\ref{thm:decision}, we extend the reductions of Theorem~\ref{thm:criterion} to $L Z_i$ for every fixed invertible~$L$ with polynomial-time computable entries, using rational centres in general position. Invertible linear maps preserve convex combinations, hence vertex sets and unoriented cycles, so for any centres $\mu'_i$ the points $\mu'_i + LZ_i$ and $L^{-1}\mu'_i + Z_i$ have the same labelled hull.

Our three layouts run in polynomial time with tolerance $\epsilon_0=t^{12b+6}\le\min(t^6,t^{12b})$. In general cap the tolerance in Condition~1 at $1$, keeping $\log_2(1/\epsilon_0)$ polynomial. Fix an integer $C > 1 + \norm{L^{-1}}_\infty$ in the induced maximum row-sum norm ($L = I_2$ if no linear map is applied) and compute $q_i \in \Q^2$ with $\norm{q_i - L\mu_i}_\infty \le \epsilon_0/(4C)$ using $\log_2(1/\epsilon_0) + O(1)$ fractional bits plus the largest coordinate bit length of $\mu_i$.

Let $D_0$ be the product of the denominators in the $q_i$, choose the least integer $j \ge 0$ with $2^{-j} \le \epsilon_0/(4C)$, put $m_0 = (4(n + 1))^8 2^j$, and output $\tilde{q}_i = q_i + (i, i^2)/(D_0 m_0)$ ($1 \le i \le n$).

Scaling $\tilde{q}_i$ by $D_0 m_0$ yields integer points congruent to $(i, i^2)$ modulo $m_0$. Each abscissa difference or orientation determinant is congruent up to sign to a \href{https://dlmf.nist.gov/1.3.E13}{Vandermonde product}~\cite{dlmf}, and each cocircularity determinant with rows $(1,x,y,x^2+y^2)$ to such a product times the sum of the four indices. To see the extra factor, subtract column~$3$ from column~$4$ and work modulo $m_0$. The last column now contains fourth powers of the indices. Reduce $X^4$ modulo the monic quartic with these four roots. Only the cubic term survives in the determinant, and its coefficient is the sum of the roots. These nonzero integers are at most $(4(n + 1))^7 < m_0$ in modulus, certifying general position. Both $D_0$ and $m_0$ have polynomial bit length. Finally, $\norm{\tilde{q}_i - L\mu_i}_\infty \le \epsilon_0/(2C)$ gives $\norm{L^{-1}\tilde{q}_i - \mu_i}_\infty < \epsilon_0$, preserving sign recovery and both promises by Condition~1.

\section{Concluding remarks}\label{sec:conclusion}

Finding a most probable convex hull remains NP-hard even when every site receives independent standard Gaussian noise. The earlier reduction used a separate noise scale at each site~\cite[Theorem~8]{delaunay}. We encode the weights of a \Part{} instance in the centres alone. Theorem~\ref{thm:main} thus resolves the common-variance question~\cite[p.~57]{delaunay} for both sets of hull labels and boundary cycles. Theorem~\ref{thm:decision} shows that comparing the maximum probability $p_*$ with a threshold is NP-hard under both the additive and the relative promises.

Both results extend to the beta and beta-prime families and the linear images in Theorem~\ref{thm:main}. Our proof uses the vertical density to separate eigenvalues and compute interactions. For labelled Delaunay triangulations, NP-hardness holds for any bounded radial density satisfying $\Prob(\norm{Z_i}>2^j)\le Cj^{-\gamma}$ for all integers $j\ge1$, with fixed integer $C\ge1$ and rational $\gamma>0$~\cite[Theorem~10]{delaunay}. Is finding a hull mode NP-hard for every such density?

For standard Gaussians, the additive guarantee $p_*-\varepsilon$ in Appendix~\ref{app:sampling} gives no positive lower bound when $p_*\le\varepsilon$. Can a polynomial-time algorithm find a set or cycle of probability at least $c\,p_*$ for some absolute $c>0$? For the value $p_*$, the relative gap in Theorem~\ref{thm:decision} can be exponentially small. Is it NP-hard to distinguish $p_*\ge\zeta$ from $p_*\le(1-1/n^k)\zeta$ for some fixed integer $k\ge1$?

\appendix
\section{Four points with the planar Cauchy law}\label{app:cauchy}

Kabluchko and Panzo~\cite{kabluchko} give an integral for $q_4$ in (3.23) of arXiv:2501.16166v2 ($d=2$, $m=1$). Kabluchko~\cite{kabluchko2020} obtains $24/\pi^2-2$ for the complementary event on a hemisphere, where four uniform points span a spherical triangle. Central projection takes great-circle arcs to segments. Its inverse $(x,y,1)/\sqrt{1+x^2+y^2}$ has area element $(1+x^2+y^2)^{-3/2}\dd x\dd y$, giving the planar Cauchy law. Here is a direct planar derivation.

Draw $Z_1,\dots,Z_4$ independently from the planar Cauchy density \mbox{$(2\pi)^{-1}(1 + x^2 + y^2)^{-3/2}$}, and write $s_v = \sqrt{1 + v^2}$. The expected edge count $3 + q_4$ equals six times the probability $p_{\mathrm{edge}}$ that $Z_1 Z_2$ is a hull edge. Almost surely $Z_1 = (x, y)$ and $Z_2 = (x', y')$ have $x \ne x'$. Write their line as $y = m x + s_m t$, where $t$ is its signed perpendicular offset in direction $(-m, 1)/s_m$. At fixed $(x, x')$, the absolute Jacobian from $(m, t)$ to $(y, y')$ is $s_m|x - x'|$. Reparametrizing along the line by $x = (s_t z - mt)/s_m$ and $x' = (s_t w - mt)/s_m$ gives $1 + x^2 + y^2 = s_t^2 s_z^2$, $1 + (x')^2 + (y')^2 = s_t^2 s_w^2$, Jacobian factor $(s_t/s_m)^2$, and $s_m|x - x'| = s_t|z - w|$.

Multiplying by both densities gives joint density $|z - w|/(4\pi^2 s_m^2 s_z^3 s_w^3 s_t^3)$ for $(m, t, z, w)$. Only $s_t^{-3}$ depends on~$t$. Since $(t/s_t)' = s_t^{-3}$ integrates to~$2$ over~$\R$, the offset~$t$ has marginal density $1/(2 s_t^3)$.

For an independent Cauchy point $Z_3 = (\tilde{x}, \tilde{y})$ at fixed slope~$m$, writing $\tilde{y} = m\tilde{x} + s_m u$ and $\tilde{x} = (s_u \tilde{z} - m u)/s_m$ gives area element $s_u\dd\tilde{z}\dd u$ and $1 + \tilde{x}^2 + \tilde{y}^2 = s_u^2 s_{\tilde{z}}^2$. Integrating out $\tilde{z}$ yields the one-dimensional Cauchy density $1/(\pi s_u^2)$, so $Z_3$ lies below the line with probability $F_{\mathrm{C}}(t) = 1/2 + \arctan(t)/\pi$. Up to null events, $Z_1 Z_2$ is a hull edge precisely when $Z_3$ and $Z_4$ lie on the same side. With $\theta = \arctan t$ and $\int\theta^2\cos\theta\dd\theta = (\theta^2 - 2)\sin\theta + 2\theta\cos\theta$ we obtain
\[
 p_{\mathrm{edge}}
 = \int_{\R} \bigl(F_{\mathrm{C}}(t)^2 + (1 - F_{\mathrm{C}}(t))^2\bigr)\frac{\dd t}{2 s_t^3}
 = \frac{1}{2} + \frac{1}{\pi^2}\int_{-\pi/2}^{\pi/2} \theta^2 \cos\theta\dd\theta
 = 1 - \frac{4}{\pi^2}.
\]
Thus $q_4 = 6(1 - 4/\pi^2) - 3 = 3 - 24/\pi^2$, and $3.14 < \pi < 3.15$ verifies $3/7 < q_4 < 3/5$.

\section{Additive approximation by counting boundaries}\label{app:sampling}

We adapt the sampler of~\cite[Lemma~22 and Theorem~23]{delaunay} to $X_i=\mu_i+A_i Z_i$ with \mbox{$n\ge3$}, rational centres, invertible rational $A_i$ and independent standard Gaussian $Z_i$. Given rational \mbox{$0<\varepsilon,\delta<1$}, take the least power of two $q_{\mathrm{bin}}\ge4n^4/\varepsilon$. For each normal coordinate, independently choose one of $q_{\mathrm{bin}}$ equiprobable bins uniformly and use its fixed interior rational representative. Return $\bot$ for any draw with a collinear triple or cocircular quadruple.

\paragraph{A uniform rounding bound.}
The sampler computes the Delaunay triangulation and reads its boundary. To extend~\cite[Lemma~22]{delaunay} from $n\ge4$ to $n\ge3$, replace the continuous normal coordinates by their representatives one at a time. Given the other $2n - 1$ coordinates, the one being rounded keeps its standard normal law and moves one site along a line. If any orientation or incircle determinant vanishes identically along that line, the draw is rejected ($\bot$) both before and after rounding. Otherwise the $\binom{n-1}{2}$ affine orientation tests and (for $n \ge 4$) $\binom{n-1}{3}$ quadratic incircle tests have at most $\binom{n-1}{2} + 2\binom{n-1}{3} \le n^3/2$ roots combined. Because bin endpoints have probability zero and representatives lie strictly inside their bins, rounding changes the triangulation only when the chosen bin contains a root, an event of probability at most $(n^3/2)/q_{\mathrm{bin}}$. Summing over all $2n$ steps yields total disagreement probability at most $n^4/q_{\mathrm{bin}} \le \varepsilon/4$. This bounds the error for any collection of boundaries.

\paragraph{One-sided concentration independent of support size.}
Take $N_{\mathrm{s}} = \lceil 32/\varepsilon^2 \rceil \lceil \log_2(2/\delta) \rceil$ independent rounded draws. Fix one convention, write $r_y$ for the rounded probability (including $r_\bot$) and $\widehat{p}_y$ for the empirical frequency (dividing by $N_{\mathrm{s}}$, including rejected draws) of each answer~$y$, and set $D_{\max} = \max_y |\widehat{p}_y - r_y|$. Bounding the maximum by the sum gives $\E[D_{\max}^2] \le \sum_y \E[(\widehat{p}_y - r_y)^2] = N_{\mathrm{s}}^{-1} \sum_y r_y(1 - r_y) \le N_{\mathrm{s}}^{-1}$. Since $\lceil \log_2(2/\delta) \rceil \ge 2$, we have $N_{\mathrm{s}} \ge 64/\varepsilon^2$ and $\E[D_{\max}] \le N_{\mathrm{s}}^{-1/2} \le \varepsilon/8$.

If a function of independent draws shifts by at most~$c_k$ when the $k$th changes, it exceeds its mean by at least $u \ge 0$ with probability at most $\exp(-2u^2/\sum_k c_k^2)$ (McDiarmid's inequality~\cite{mcdiarmid}). Changing one draw moves each frequency by at most $1/N_{\mathrm{s}}$, so the same bound holds for $D_{\max}$. Taking $c_k=1/N_{\mathrm{s}}$ gives
\[
 \Prob(D_{\max} > \varepsilon/4)
 \le \Prob\bigl(D_{\max} - \E[D_{\max}] \ge \varepsilon/8\bigr)
 \le \exp\!\left(-\frac{2(\varepsilon/8)^2}{N_{\mathrm{s}}(1/N_{\mathrm{s}})^2}\right)
 = \exp\!\left(-\frac{N_{\mathrm{s}}\varepsilon^2}{32}\right) \le \frac{\delta}{2},
\]
as $\log_2(2/\delta) \ge \ln(2/\delta)$. Taking a union bound over both conventions and adding the $\varepsilon/4$ rounding bound guarantees, with probability at least $1 - \delta$, that $|\widehat{p}_y - p(y)| \le \varepsilon/2$ simultaneously for every answer~$y$ in both conventions. On this event, the largest valid empirical frequency estimates $p_*$ within $\varepsilon/2$, and any most frequent valid answer $\widehat{y}$ satisfies $p(\widehat{y}) \ge \widehat{p}_{\widehat{y}} - \varepsilon/2 \ge \widehat{p}_{y_*} - \varepsilon/2 \ge p_* - \varepsilon$ for any mode~$y_*$. Break ties by first occurrence. If all draws are rejected, every valid answer ties at zero, so we return the input label order with frequency~$0$.

\paragraph{Rational bin representatives and bit complexity.}
Each bin draw uses $\log_2 q_{\mathrm{bin}} = s - 1$ bits, where $s$ is the bit length of $q_{\mathrm{bin}}$. For bin $0 \le j < q_{\mathrm{bin}}$, target the midpoint quantile $v = (j + 1/2)/q_{\mathrm{bin}}$ and bisect on $[-s - 2, s + 2]$. The standard normal tail $1 - \Phi(r)$, $r \ge 1$, is at most $\int_r^\infty x e^{-x^2/2}\dd x=e^{-r^2/2}$, so at most $1/(8 q_{\mathrm{bin}})$ at $r = s + 2$, bracketing all targets. Set $M_{\mathrm{cut}} = s + 6$, $m_{\mathrm{deg}} = 2M_{\mathrm{cut}}^2 + 2M_{\mathrm{cut}} + 7$, $T_{\mathrm{erf}}(r) = \sum_{i=0}^{m_{\mathrm{deg}}} (-1/2)^i r^{2i+1}/(i!\,(2i+1))$, and $\widehat{\Phi}(r) = 1/2 + T_{\mathrm{erf}}(r)/(2 T_{\mathrm{erf}}(M_{\mathrm{cut}}))$. For $0 \le u \le M_{\mathrm{cut}}^2/2$, the series for $e^{2u}$ and $e < 4$ bound the Taylor remainder of $e^{-u}$ by $u^{m_{\mathrm{deg}}+1}/(m_{\mathrm{deg}}+1)! \le e^{2u}/2^{m_{\mathrm{deg}}+1} \le 2^{-2M_{\mathrm{cut}}-8}$. Integrating at $u = x^2/2$ bounds $|w - z|$ by $\xi = 1/(128 q_{\mathrm{bin}})$ on $|r| \le M_{\mathrm{cut}}$, where $w = T_{\mathrm{erf}}(r)/\sqrt{2\pi}$ and $z = \Phi(r) - 1/2$. The tail beyond $M_{\mathrm{cut}}$ is also at most $\xi$. Thus $a=T_{\mathrm{erf}}(M_{\mathrm{cut}})/\sqrt{2\pi}$ has $|1-2a|\le4\xi$. Since $2a\ge1/2$ and $|z|\le1/2$, $|\widehat{\Phi}(r)-\Phi(r)|\le (|w-z|+|z|\,|1-2a|)/(2a)\le6\xi<1/(16q_{\mathrm{bin}})$.

Stop bisection once $|\widehat{\Phi}(r) - v| \le 1/(8 q_{\mathrm{bin}})$ (otherwise $\widehat{\Phi}(r) - v$ has the sign of $\Phi(r) - v$). After $2s + 6$ steps the half-width is at most $1/(8 q_{\mathrm{bin}})$, and since $\Phi$ is $1$-Lipschitz the final midpoint satisfies $|\Phi(r) - v| < 1/(2 q_{\mathrm{bin}})$. So $r$ lies strictly inside bin~$j$, with bit length polynomial in~$s$.

Exact rational determinant signs yield validity and all triangles. Edges incident to one triangle form the boundary, yielding vertex incidence vectors (for sets) and undirected adjacency matrices (for cycles, listed from the lexicographically first directed boundary edge). Let $L_{\mathrm{in}}$ be the binary input length (including $\varepsilon, \delta$) and put $W_{\mathrm{in}} = L_{\mathrm{in}} + \lceil 1/\varepsilon \rceil + 1$. Since $n \le L_{\mathrm{in}}$ and the denominator of $\delta$ is at most $2^{L_{\mathrm{in}}}$, we have $\lceil \log_2(2/\delta) \rceil \le W_{\mathrm{in}}$, $\lceil 32/\varepsilon^2 \rceil \le 32 W_{\mathrm{in}}^2$, and $\log_2 q_{\mathrm{bin}} \le 2 + 4n + \lceil 1/\varepsilon \rceil \le 4 W_{\mathrm{in}}$, so the number of fair random bits is $\ell = N_{\mathrm{s}}(2n)\log_2 q_{\mathrm{bin}} \le (32 W_{\mathrm{in}}^3)(2 W_{\mathrm{in}})(4 W_{\mathrm{in}}) = 256 W_{\mathrm{in}}^5$. One machine writes $\ell$ in binary in time $\poly(L_{\mathrm{in}})$. A second reads the input and $\ell$ fair bits and outputs both lists and frequencies in time $\poly(W_{\mathrm{in}})$.

\section{Why the formal verifiers capture NP}\label{app:machines}

Lean proves that \texttt{NativeNP} equals NP on binary languages. In Karp's definition~\cite[Definition~4]{karp}, $L\in\mathrm{NP}$ precisely when it has a polynomial-time verifier $V$ and a polynomial $p$ such that $x\in L$ exactly when $V$ accepts $(x,y)$ for some $y$ with $|y|\le p(|x|)$. We encode each bit $b$ of $x$ as $1b$ and append $0y$. The verifier must halt on every pair.

In \texttt{NativeNP}, three writable, two-way infinite tapes over $\{0,1,\text{blank}\}$ initially hold $x$, exactly $P(|x|)$ certificate bits and blanks. The first matching rule updates the state, cells and heads and emits at most one bit. The run ends after $(|x|+P(|x|)+2)^d$ steps or when no rule applies. Acceptance requires a first output bit of~$1$. Here $d$ is fixed and $p,P\in\N[X]$.

For $m=p(|x|)$, set $P=p+1$ and encode $y$ as $y\,1\,0^{m-|y|}$. Reject the all-zero word. The last~$1$ separates $y$ from the padding. Two stacks simulate a one-tape verifier. A right move pushes the scanned symbol onto the left stack and pops the right stack, using a blank if empty. The three tapes implement both stacks in polynomial time, so a fixed $d$ suffices.

Conversely, one tape checks the exact length and simulates the clock and rules. Each stack has a track. Two sweeps per instruction give a bound of $(r+2)(4(N+r+1)+5)$ steps for $r$ stack instructions on $N$ input bits. For a fixed deterministic multitape machine halting within $t$ steps, reproducing its verdict or binary output on tape~0 takes $r\le 3N+4+2t$ instructions, hence at most $150(N+t+1)^2$ one-tape steps (compare~\cite[Theorem~7.8]{sipser}).

A nondeterministic machine guesses a certificate and runs the verifier. Conversely, a certificate records branch choices~\cite[Theorem~1]{karp}. Karp requires a polynomially short accepting branch for each accepted input. We bound the time on every branch by a polynomial~\cite[Definition~7.9]{sipser}. The simulations preserve every query bit and the decoder's verdict.

\end{document}